\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black,
  pdftitle={Irrationality Exponents and Transcendence of the 3x+1 Conjugacy Map on Sturmian Words},
  pdfauthor={Elias De Jesus},
  pdfsubject={2-adic Diophantine approximation; Sturmian words; the 3x+1 conjugacy map},
  pdfkeywords={3x+1 problem, conjugacy map, Sturmian word, 2-adic transcendence, Ridout's theorem,
    initial critical exponent, irrationality exponent, Christoffel word, continued fraction}]{hyperref}
\usepackage{url}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\newtheorem*{theoremR}{Theorem R}
\newtheorem*{theoremS}{Theorem S}

\DeclareMathOperator{\lcp}{lcp}
\DeclareMathOperator{\ice}{ice}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Zt}{\Z_2}
\newcommand{\Qt}{\Q_2}
\newcommand{\PH}{\Phi}
\newcommand{\gs}{\gamma^{*}}
\newcommand{\Av}{A(\gamma)}
\newcommand{\om}{\omega_1^{(2)}}
\newcommand{\vtwo}{v_2}
\newcommand{\mut}{\mu_2}
\newcommand{\Xqp}{X(q,p)}
\newcommand{\wsh}{w^{\mathrm{sh}}}

\begin{document}

\title[Irrationality exponents and transcendence of the $3x+1$ conjugacy map]
      {Irrationality Exponents and Transcendence of the $3x+1$ Conjugacy Map
       on Sturmian Words}
\author{Elias De Jes\'us}
\address{Independent Researcher}
\email{dejesuselias10@gmail.com}
\urladdr{https://orcid.org/0009-0007-0190-9143}
\date{Version 3, November 2026}

\subjclass[2020]{Primary 11J61; Secondary 11B83, 68R15, 11J81}
\keywords{$3x+1$ problem, conjugacy map, Sturmian word, $2$-adic transcendence,
Ridout's theorem, initial critical exponent, irrationality exponent,
Christoffel word, continued fraction}

\begin{abstract}
Let $T$ be the $3x+1$ map on the $2$-adic integers and let $\PH\colon\Zt\to\Zt$ be the
Bernstein--Lagarias conjugacy map, which sends a parity vector to the unique $2$-adic integer
realising it. For the characteristic Sturmian word $c_\gamma$ of irrational slope $\gamma$ we
classify the $2$-adic irrationality exponent $\mut(\PH(c_\gamma))$. Write
$\Av=\max(1,\gamma\log_2 3)$, and let $\lambda,\Lambda$ be the lower and upper limits of
$q_{k+1}/q_k$.

The engine is L\'opez--Stoll's $2$-adic determinant identity, transported across the affine
passage from the mechanical word $1c_\gamma$ to $c_\gamma$. The approximants
$S_k=\PH(W_k^{\infty})$ attached to the convergents are then already in lowest terms, with reduced
denominator exactly $|2^{q_k}-3^{p_k}|$; their approximation depth is exactly $q_k+q_{k+1}-2$ and
the absolute value of their adjacent determinant exactly $2^{q_k+q_{k+1}-2}$. Coprimality of
numerator and denominator is
thus a consequence of the inherited determinant, and it gives
$\log_2 H(S_k)=\Av\,q_k+O(\log q_k)$ at every slope.

We deduce that $\mut(\PH(c_\gamma))$ is finite if and only if $\gamma$ has bounded partial
quotients, with
$(1+\Lambda)/\Av\le\mut\le\max\{(1+\Lambda)/\Av,\,1+\Av\lambda/(1+\lambda-\Av)\}$; the two bounds
coincide on an explicit region, where $\mut=\ice(c_\gamma)/\Av$ exactly --- in particular whenever
$\Av=1$ or $\Lambda\ge7$, and at four explicit slopes above $\log_3 2$. The same identities give
transcendence of $\PH(c_\gamma)$, $\PH(1c_\gamma)$, $\PH(0c_\gamma)$ and of every shift at every
slope whose partial quotients are not eventually all $1$, and for $\gamma<\gs=(3+\sqrt5)/(4\log_2
3)$ without restriction. Transcendence for all Sturmian words was first proved by
Allikvere~\cite{Allikvere26}; the route here is independent.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The conjugacy map and the Periodicity Conjecture}
The $3x+1$ map is defined on the $2$-adic integers $\Zt$ by
\[
T(x)=\frac{3x+1}{2}\quad(x\text{ odd}),\qquad T(x)=\frac{x}{2}\quad(x\text{ even}),
\]
and the $2$-adic shift by $S(x)=(x-1)/2$ for $x$ odd and $S(x)=x/2$ for $x$ even, so that $S$ shifts
the $2$-adic digit expansion. Bernstein and Lagarias \cite[\S1]{BL96} proved that $T$ and $S$ are
conjugate: there is a unique homeomorphism $\PH\colon\Zt\to\Zt$ with $\PH(0)=0$ and
\begin{equation}\label{eq:conj}
  \PH\circ S\circ\PH^{-1}=T .
\end{equation}
Identifying a word $v=v_0v_1v_2\cdots\in\{0,1\}^{\N}$ with the $2$-adic integer $\sum_k v_k2^k$, the
inverse $\PH^{-1}(x)=\sum_{k\ge0}\bigl(T^k(x)\bmod 2\bigr)2^k$ is the \emph{parity vector} of $x$,
so $\PH(v)$ is the unique $x\in\Zt$ whose parity vector is $v$, and \eqref{eq:conj} reads
\begin{equation}\label{eq:shift}
  \PH(\sigma v)=T(\PH(v)),
\end{equation}
$\sigma$ being the shift on words. A $2$-adic integer is rational if and only if its digit
expansion is eventually periodic; and if $v$ is eventually periodic then $\PH(v)\in\Q$, by
Proposition~\ref{prop:shadow} below. The \emph{Periodicity Conjecture}, which goes back to Lagarias's survey \cite{Lagarias85} and is
stated in the form below in \cite[Abstract]{LS09} and \cite[\S1]{LS21}, asserts the converse:

\begin{question}[Periodicity Conjecture; open]\label{q:per}
Is the parity vector of every rational $2$-adic integer eventually periodic? Equivalently: is
$\PH(v)$ irrational for every aperiodic $v\in\{0,1\}^{\N}$?
\end{question}

Nothing in the present paper bears on Question~\ref{q:per} in general: it quantifies over an
uncountable family of words. What can be done is to settle it, and more, on thin but genuinely
aperiodic families. The thinnest are the Sturmian words, of factor complexity $p(L)=L+1$.

\subsection{Prior irrationality results}
For Sturmian words Question~\ref{q:per} is a theorem. Write $\beta=\log_3 2=0.6309297\ldots$ for the
\emph{resonance} slope. Three strands of prior work:

\begin{itemize}
\item Monks and Yazinski \cite[Theorem 2.7(b)]{MY04} proved that a rational $2$-adic integer with
  infinite orbit has lower ones-density at least $\beta$. Contrapositively, $\PH(v)\notin\Q$ for
  every aperiodic $v$ of lower ones-density $<\beta$; in particular for every Sturmian word of slope
  $\gamma<\beta$.
\item L\'opez and Stoll \cite[\S4]{LS09} proved that the \emph{real} value
  $\PH_{\R}(m_\alpha)$ is irrational for $1>\alpha>\beta$, using the continued fraction of their
  Corollary~2, with a dual construction below $\beta$. This is a different number from the $2$-adic
  $\PH$; see Remark~\ref{rem:real}. Their later preprint \cite[Theorem 1]{LS21} concerns the
  $2$-adic value; we cite it as context only and depend on it nowhere.
\item Irrationality of $\PH(s)$ for every Sturmian word was obtained in 2026 by four independent
  routes: Pham \cite{Pham26} (22 July, counting after Dubickas), Allikvere
  \cite[Corollary 3.4]{Allikvere26} (25 July, periodic-shadow height bound, with the critical
  slope in Remark~3.5), Cassidy \cite[Theorems R and S]{Cassidy26} (22 September, repetition
  criterion, also for $3x+r$, $5x+1$ and Mahler's map), and the author
  \cite[Theorems 8.5 and 10.1, Corollary 10.5]{DJirr} (23 September, the exact depth law with
  effective height floors). Of these, \cite{DJirr} is the one whose ingredients this paper
  reuses. See \S\ref{ss:priority} for the dated record.
\end{itemize}

Irrationality says $\PH(s)$ is not a rational point. It says nothing about whether $\PH(s)$ is
algebraic. That gap was first closed by Allikvere \cite{Allikvere26}; this paper closes it
independently, by a different route and for the words and slopes stated below.

\subsection{Main results}\label{ss:main}
Let $\gamma\in(0,1)$ be irrational with continued fraction $\gamma=[0;a_1,a_2,\dots]$ and
convergent denominators $q_k$. Let $c_\gamma$ be the characteristic Sturmian word of slope $\gamma$
and let $1c_\gamma$, $0c_\gamma$ be the two mechanical words of slope $\gamma$ at intercept $0$.
Put
\[
  \Av:=\max(1,\gamma\log_2 3),\qquad
  \gs:=\frac{1+\varphi}{2\log_2 3}=\frac{3+\sqrt5}{4\log_2 3}=0.8258977696818354644\ldots,
\]
where $\varphi=(1+\sqrt5)/2$, and let $\ice$ denote the initial critical exponent of
Berth\'e--Holton--Zamboni \cite[\S2]{BHZ06} (Definition~\ref{def:ice}). Our normalisation of the
$2$-adic Koksma exponent $\om$ is fixed in \S\ref{ss:norm}.

One notational warning, used consistently from here on. For a \emph{single} rational $R$ with
$H(R)>1$ and $0<|\xi-R|_2$ --- so that $\log_2H(R)>0$ and $\vtwo(\xi-R)<\infty$, and both sides
below are finite --- we write
\begin{equation}\label{eq:wsh}
  \wsh(R):=\frac{\vtwo(\xi-R)}{\log_2 H(R)}-1
\end{equation}
for its individual approximation exponent. This is a property of one rational, whereas $\om$ and
$\mut$ are defined by \emph{infinitely many} approximants; a large $\wsh$ at one level is not a
lower bound for $\om$. Every numerical table below reports $\wsh$, and $\om$ or $\mut$ appear only
where an infinite family or an upper-bound theorem justifies them.

\begin{theorem}[Quantitative form]\label{thm:quant}
For every irrational $\gamma\in(0,1)$,
\[
  \om\bigl(\PH(c_\gamma)\bigr)\;\ge\;\frac{\ice(c_\gamma)}{\Av}-1
  \;=\;\frac{1+\limsup_{k}q_{k+1}/q_k}{\Av}-1 .
\]
\end{theorem}

\begin{theorem}[Transcendence]\label{thm:main}
Let $\gamma\in(0,1)$ be irrational and suppose
\begin{equation}\label{eq:T}
  \ice(c_\gamma)>2\Av . \tag{T}
\end{equation}
Then $\PH(c_\gamma)$ is transcendental, and so are $\PH(1c_\gamma)$, $\PH(0c_\gamma)$ and
$\PH(\sigma^k 1c_\gamma)$ for every $k\ge0$.
\end{theorem}

\begin{corollary}[Unconditional range]\label{cor:uncond}
For every irrational $\gamma<\gs$ the numbers $\PH(c_\gamma)$, $\PH(1c_\gamma)$, $\PH(0c_\gamma)$
and $\PH$ of every shift of these words are transcendental. In particular they are transcendental at
the resonance slope $\gamma=\beta=\log_3 2$, \emph{with no hypothesis on the partial quotients of
$\log_2 3$}.
\end{corollary}

\medskip
Version~3 adds the exponent side, in \S\ref{sec:exponent}. Write
$\lambda=\liminf_k q_{k+1}/q_k$, $\Lambda=\limsup_k q_{k+1}/q_k$ and $\mut=1+\om$.

\begin{theorem}[Christoffel periods have coprime shadows;
  Theorem~\ref{thm:coprime}]\label{thm:coprimeintro}
For coprime $0<p<q$ and every cyclic rotation $w$ of the Christoffel word $\Xqp$,
$\gcd(c_w,2^{q}-3^{p})=1$. Consequently the reduced denominator of $\PH(W_k^{\infty})$ is exactly
$|2^{q_k}-3^{p_k}|$ and $\log_2 H(\PH(W_k^{\infty}))=\Av q_k+O(\log q_k)$ at every slope
(Corollary~\ref{cor:height}), and the absolute value of the adjacent determinant of these
approximants is exactly $2^{q_k+q_{k+1}-2}$ (Proposition~\ref{prop:depth2}).
\end{theorem}

\begin{theorem}[Dichotomy; Theorem~\ref{thm:dichotomy}]\label{thm:dichintro}
For every irrational $\gamma\in(0,1)$, $\mut(\PH(c_\gamma))<\infty$ if and only if the partial
quotients of $\gamma$ are bounded; and in the bounded case
\[
  \frac{1+\Lambda}{\Av}\ \le\ \mut\bigl(\PH(c_\gamma)\bigr)\ \le\
  \max\Bigl\{\frac{1+\Lambda}{\Av},\ 1+\frac{\Av\lambda}{1+\lambda-\Av}\Bigr\}.
\]
Where the two coincide the exponent is exact (Corollary~\ref{cor:exact}); this includes every
bounded-type $\gamma\le\beta$, where $\mut=1+\Lambda$, and four explicit slopes above $\beta$.
\end{theorem}

\begin{corollary}[Corollaries~\ref{cor:nonnoble} and \ref{cor:lambda7}]\label{cor:introextra}
If the partial quotients of $\gamma$ are not eventually all $1$ then \eqref{eq:T} holds at every
slope, so $\PH(c_\gamma)$ and its companions are transcendental and
$\mut\ge(2+\sqrt2)/\log_2 3=2.1541289\ldots$; the only slopes outside the reach of the single-place
argument are the countably many \emph{noble} ones with $\gamma\ge\gs$. And if $\gamma$ is of
bounded type with $\Lambda\ge7$ then $\mut=\ice(c_\gamma)/\Av$ exactly.
\end{corollary}

\noindent
Theorem~\ref{thm:coprimeintro} is Theorem 7.6 of \cite{DJexp}, reproved here in full as a uniform
and elementary statement; the coprimality the exponent argument needs, and indeed the general
statement itself, follow from L\'opez--Stoll's determinant after the identification of the
approximants (Propositions~\ref{prop:signdet} and \ref{prop:oddindex});
Theorem~\ref{thm:dichintro} is a new combination of it with Theorem~\ref{thm:quant}, the depth law,
and the measure lemma of \cite[Lem.~2]{BP18}. Neither bears on arbitrary intercepts, on
effective integer-target bounds, or on $3x+1$ orbits; see \S\ref{ss:nonclaims} and \S\ref{ss:region}.

Two complements. If the partial quotients of $\gamma$ are unbounded then $\ice(c_\gamma)=\infty$ and
the conclusion sharpens to a Liouville statement (Theorem~\ref{thm:liouville}); if they are bounded
then $\PH(c_\gamma)$ has a finite irrationality measure
(Theorem~\ref{thm:Bstar} for $\gamma\le\beta$, Theorem~\ref{thm:dichintro} at every slope). We
write ``finite'' and not ``effective'': the proof of Lemma~\ref{lem:P} absorbs finitely many
exceptions into $C$ without exhibiting a bound, and the choice of the index $N$ there depends on
unquantified rates of convergence. No constant is exhibited here, and boundedness of the partial
quotients does not by itself supply the convergence information needed to choose that index. The
exponent bounds themselves need no effectivity.

Theorem~\ref{thm:main} and Corollary~\ref{cor:uncond} answer problem~(3) of \cite[\S12]{DJirr}
--- ``is $\PH(1c_\beta)$, or $\PH(1c_\gamma)$ for a given irrational $\gamma$, transcendental
over $\Q$?'' --- for every irrational $\gamma<\gs$, the resonance slope $\gamma=\beta$ included.
Two integer-target questions must be kept apart. Problem~(2) of \cite[\S12]{DJirr} asks for the
\emph{existence} of $\mu<\infty$ and $C>0$ with $|\PH(1c_\gamma)-y|_2\ge C|y|^{-\mu}$ for all
\emph{integers} $y\ge1$; it does not ask for effective constants. \cite[Open Problem 2]{DJedge}
asks for an \emph{effective} bound. A finite approximation measure against all rationals restricts
automatically to integer targets, an integer being a rational of height itself, so
Theorem~\ref{thm:dichotomy} \emph{partially answers the existential question}, for the
bounded-type slopes it covers --- with constants that are in general ineffective. At $\gamma=\beta$ the
bounded-type argument cannot be applied unconditionally, since boundedness of the partial quotients
of $\log_2 3$ is unknown. The effective question is untouched here; see
\S\ref{ss:integer} and \cite{Houze26}.

\subsection{Non-claims}\label{ss:nonclaims}
Stated plainly, so that the scope is not inferred from the title. This paper does \emph{not} bear on
the convergence of the $3x+1$ map on the positive integers, nor on the existence of divergent or
cyclic orbits. It does not prove the Periodicity Conjecture (Question~\ref{q:per}), which quantifies
over an uncountable family of aperiodic parity vectors; the Sturmian words form a
measure-zero subfamily of $\{0,1\}^{\N}$, having zero entropy. The slopes themselves are
\emph{uncountable} --- every irrational in $(0,1)$ is one, a set of full Lebesgue measure --- and so
is the set of intercepts at a fixed slope; what is countable is the set of intercepts reached from
one word by shifting, namely $\{\{m\gamma\}:m\in\Z\}$ (\S\ref{ss:intercepts}). It proves nothing for slopes $\gamma\ge\gs$ except what
Theorem~\ref{thm:main} gives under its hypothesis~\eqref{eq:T}, and $\gs$ is sufficient, not
necessary: slopes above $\gs$ with large partial quotients still satisfy \eqref{eq:T}
(\S\ref{ss:aboveg}). It says nothing about intercepts other than $0$ beyond \S\ref{ss:intercepts},
and it does not establish or improve any \emph{effective} integer-target bound: that is
\cite[Open Problem 2]{DJedge}. The bounded-type results do restrict to integer targets
automatically, which partially answers the existential problem~(2) of \cite[\S12]{DJirr} for the
slopes they cover, but with ineffective constants and with nothing at the resonance slope
(\S\ref{ss:integer}). No claim of priority is made over \cite{Allikvere26} or
\cite{Cassidy26}; see \S\ref{ss:priority} and \S\ref{sec:related}.

\subsection{Epistemic tiers}\label{ss:tiers}
Three labels are used, and used consistently. \textbf{T1}: proved here or quoted from a cited source
with its hypotheses checked --- Theorems~\ref{thm:quant}--\ref{thm:main},
Corollary~\ref{cor:uncond}, Propositions~\ref{prop:iso}--\ref{prop:irr},
Theorems~\ref{thm:liouville} and \ref{thm:Bstar}, the two propositions of
\S\ref{sec:truncations}, and all of \S\ref{sec:exponent} except its two tables. \textbf{T2}: established by exact integer or $2$-adic computation, with the
precision stated --- every table and every numerical assertion in Appendix~\ref{app:verif},
Example~\ref{ex:witness}, the complexity table of \S\ref{ss:notcor}, the table of
\S\ref{ss:region}, and the quartic witness in the footnote of \S\ref{ss:norm}. No floating-point number decides any inequality anywhere in this paper.
\textbf{T3}: interpretation, flagged as such in the text --- the reading of \eqref{eq:terms} as the
reason the archimedean place is unavailable, and the discussion in \S\ref{sec:scope}. Formal verification is a fourth
thing, and it is not a tier: what is machine-checked is listed, result by result, in
\S\ref{ss:leancover}, and \textbf{no part of this paper is described as formally verified beyond
that list}.

\subsection{Why this is not a corollary of the digit-based criteria}\label{ss:notcor}
There is a well-developed theory which concludes transcendence from low complexity of a \emph{digit
expansion}: Ferenczi--Mauduit \cite{FM97} for low-complexity $b$-ary expansions, the combinatorial
transcendence criterion of Adamczewski--Bugeaud \cite{AB07} and its $p$-adic analogues, and --- the
closest formal match --- Ooto \cite{Ooto16}, who proves that an irrational $p$-adic number whose
\emph{Hensel digits} form an automatic, primitive morphic or Sturmian sequence is an $S$-, $T$- or
$U_1$-number. Had any of these applied, Theorem~\ref{thm:main} would be a corollary, and Ooto's
theorem would in addition supply the Mahler class.

\emph{None of them has been shown to apply, for two independent reasons.} First, the wrong
coordinate: the Sturmian structure of our object lives in the parity vector, not in the digits, and
$\PH$ destroys it on the way to the digits. This is measurable, and \S\ref{ss:hensel} measures it.
From $25\,779$ certified Hensel digits of $\PH(c_\beta)$ the factor-complexity function attains the
maximum $2^{n}$ at every length $n\le11$, against the parity word's $n+1$. What that establishes is
that the digit word of $\PH(c_\beta)$ is \textbf{not Sturmian}, and that it admits no complexity
bound $Cn$ with $C<186$. It does \emph{not} establish non-automaticity, nor the failure of an
asymptotic linear bound with a larger constant; so the right statement is that the Hensel-digit
hypotheses these criteria require \emph{have not been established}, not that they provably fail.

\emph{Second, the denominators are not $S$-units.} Our approximants are the periodic shadows
$\PH(W^\infty)=c_W/(2^{\ell}-3^{k})$ of Proposition~\ref{prop:shadow}. No fixed finite set $S$ of
primes contains the prime divisors of $2^{\ell}-3^{k}$ for all $\ell,k$: if $2,3\in S$ and
$2^{\ell}-3^{k}$ were an $S$-unit $u$, then $2^{\ell}/u-3^{k}/u=1$ would be a two-term $S$-unit
equation, which has only finitely many solutions \cite{Evertse84,EvertseGyory15}; only finiteness is
used, so the ineffectivity of that theorem costs nothing. Ridout's $S$-unit refinement buys a full
unit of exponent when the denominator is an $S$-unit, and we get no such gain. This is why the
threshold in \eqref{eq:T} is $2\Av$ and not $\Av$, and why initial squares --- $\ice\ge2$, which
holds for every Sturmian word \cite[Theorem 1]{ADQZ2001} --- are \emph{not} enough at $\Av=1$: they
give $\om\ge1$, the Ridout borderline, which proves nothing. The entire margin of the proof is the
amount by which Berth\'e--Holton--Zamboni's floor $1+\varphi=2.6180\ldots$ exceeds $2$. It is a
statement about the family of approximants used here, not about every possible single-place
argument.

\subsection{Formal verification}\label{ss:leancover}
The Lean~4 development \cite{DJlean} has exactly one axiom, Theorem R, and no \texttt{sorry} outside
an explicitly labelled stub file. Its coverage is uneven, and
Appendix~\ref{app:lean} gives it result by result, transcribed from the development's own statement
inventory at the cited tag. In brief: Corollary~\ref{cor:uncond} is proved in full, shifts
included; Theorem~\ref{thm:quant} is \textbf{not} formalised; and neither is any part of
\S\ref{sec:exponent} beyond the arithmetic core of Theorem~\ref{thm:coprime}. \textbf{No part of
this paper is described as formally verified beyond that inventory.}

\subsection{The bridge}\label{ss:bridge}
The contribution of this paper, and of \cite{DJirr} before it, is best described as a bridge rather
than a technique. The Bernstein--Lagarias isometry (Proposition~\ref{prop:iso}) says
\[
  \vtwo\bigl(\PH(v)-\PH(w)\bigr)=\lcp(v,w),
\]
so the $2$-adic approximation depth of a periodic shadow is \emph{exactly} a longest common prefix.
A repetition in the parity word is therefore a Diophantine approximation, with no loss. What the
bridge costs is height: the shadow of a block of length $\ell$ has
$\log_2 H\le\Av\,\ell+O(\log\ell)$ (Proposition~\ref{prop:height}). Hence
\[
  \text{Diophantine exponent of }\PH(s)\;\longleftrightarrow\;
  \frac{\text{repetition exponent of }s}{\Av},
\]
and any theorem about initial repetitions in Sturmian words becomes a theorem about $\PH$. The two
payoffs recorded so far are irrationality \cite{DJirr}, which needs only that the repetitions are
unbounded, and transcendence (this paper), which needs them to beat $2\Av$.

The two differ by exactly one factor of two in the exponent, and that factor is the whole of the
distance between the two papers. Irrationality \cite[\S10]{DJirr} needs the initial repetition
exponent of $s$ to exceed $\Av$: a shadow of height $2^{\Av\ell+O(\log\ell)}$ agreeing with
$\PH(s)$ to depth $>\Av\ell$ is already incompatible with a fixed rational value. Transcendence
needs the exponent to exceed $2\Av$, because Theorem R --- the $2$-adic Ridout theorem --- bites
only beyond approximation exponent $2$, equivalently $\om>1$ in the normalisation of
\S\ref{ss:norm}. What supplies the second, and with room to spare, is the
Berth\'e--Holton--Zamboni floor $\ice(c_\gamma)\ge1+\varphi=2.6180\ldots$
(Proposition~\ref{prop:icefloor}); the inequality $1+\varphi>2\Av$ is exactly the condition
$\gamma<\gs$ of Corollary~\ref{cor:uncond}.

\subsection{What is new here}
Relative to \cite{Allikvere26}, whose Theorem~4.4 already gives transcendence for every Sturmian
word of slope $\delta<0.791798\ldots$ and whose Theorem~5.4 gives it for every Sturmian word of
every slope, what is new here is: the quantitative bound $\om\ge\ice/\Av-1$ of
Theorem~\ref{thm:quant}, obtained through $c_\gamma$; the slope range $(0.791798\ldots,\gs)$ at
intercept $0$; the parity obstruction of \S\ref{sec:parity} with the witness of
Example~\ref{ex:witness}; Theorem~\ref{thm:liouville}, which places $\PH(c_\gamma)$ in Mahler's
class $U_1$ for unbounded partial quotients, a classification \cite{Allikvere26} does not make;
Theorem~\ref{thm:Bstar}, the finite measure for bounded type at $\gamma\le\beta$; and the
Lean~4 formalization \cite{DJlean}. The transcendence conclusion itself, for
$\gamma<0.791798\ldots$, is contained in \cite[Theorem 4.4]{Allikvere26}.

Three ingredients are the author's \emph{prior} work. They are quoted here with exact locators and
are not claimed as new, and two of the three are in turn inherited from \cite{LS09}. Both
branches of the depth law for the mechanical shadows follow from L\'opez--Stoll's corrected
approximants, \cite[eq.~(9) and Lemma 21]{LS09}; \cite[Theorem 8.3]{DJirr} gives a direct
derivation in accelerated-word coordinates, which is the form used in \S\ref{sec:parity} (see
Remark~\ref{rem:depthfromP1}). The height bound $c_W\le3\ell\max(2^{\ell},3^{k})$ for cyclic
permutations of standard words is \cite[Lemma 10.4]{DJirr} (Proposition~\ref{prop:height}). The
affine transfer identities are already recorded in \cite[p.~144]{LS09}, in the $2$-adic
normalisation and for every irrational slope; \cite[Corollaries 7.1 and 8.8]{DJirr} re-derives
them, and here they transfer the conclusions between the corresponding words
(equation~\eqref{eq:affine}). Everything else is inherited:
in particular the isometry is \cite{BL96}, the periodic shadows and their approximation depths are
\cite[Theorem 1]{LS09}, the term-size estimate is \cite[Lemma 43, \S11]{LS21}, the $\ice$ formula
and its floor are \cite[\S4.2]{BHZ06}, and the threshold is \cite[Theorem 1.3]{BK18}. Where we
keep a proof of an inherited statement it is labelled a re-derivation. A table of every ingredient
against its prior source accompanies this paper.

\subsection{Priority and independence}\label{ss:priority}
The dated record is as follows. On 5 June 2026 the author introduced $\Xi_\alpha$ and the exact
agreement-depth law with convergent periodic words \cite[Lemma 5.1, Theorem 7.1]{DJcarry}; on
8 June 2026, $\Xi_{\alpha,\beta}$ for every intercept, its identification as a Hecke--Mahler value
at $(1/3,2)$, and $\Xi\notin\Z$, with irrationality and an effective measure --- or transcendence
by a $2$-adic Mahler method --- posed there as Open Problems~1 and~2 \cite{DJedge}. On 22 July 2026
Pham \cite{Pham26} obtained irrationality for Sturmian words by a counting route. On 25 July 2026
Allikvere \cite{Allikvere26} proved transcendence, and did so by both routes: irrationality for
every Sturmian word (Corollary~3.4, with Remark~3.5 at the critical slope); transcendence by
Ridout's theorem for slopes $\delta<0.791798\ldots$ (Theorem~4.4); and, from a Subspace-shadow
criterion proved there in full (Theorem~5.3), transcendence for \emph{every} Sturmian word of
\emph{every} slope (Theorem~5.4), with a prefix-exponent form needing no density (Corollary~5.5)
and Thue--Morse block codings (Theorem~5.9). His drift pressure $m(\delta)=\max(1,\delta\log_2 3)$
is the height exponent written $\Av$ here. On 22 September 2026 Cassidy \cite[\S4.6]{Cassidy26}
recorded, independently, an unaudited sketch of the Subspace route. On 23 September 2026 the author
proved irrationality independently, via the depth law and with effective height floors
\cite{DJirr}.

This paper, of 7 October 2026, gives an independent transcendence proof by Ridout's theorem in the
single-prime form \cite[Theorem 1.3]{BK18}, for $c_\gamma$, $1c_\gamma$, $0c_\gamma$ and their
shifts at every irrational slope $\gamma<\gs$, together with a Lean~4 formalization
\cite{DJlean} in which Ridout's theorem is the sole axiom. Using only Ridout, that slope range exceeds the
all-intercept range $\delta<0.791798\ldots$ of \cite[Theorem 4.4]{Allikvere26}; the gain comes
from the Berth\'e--Holton--Zamboni floor $\ice(c_\gamma)\ge1+\varphi$
(Proposition~\ref{prop:icefloor}), which is specific to the characteristic word, in place of the
all-intercept Bugeaud--Kim repetition bound $2.50994\ldots$ used there. \emph{The two results
are incomparable}: \cite[Theorem 4.4]{Allikvere26} reaches every intercept, this paper reaches
larger slopes at intercept $0$, and \S\ref{ss:intercepts} exhibits Sturmian words with
$\ice=2$ exactly, for which the present route gives nothing. In word class and slope range taken
together, \cite[Theorem 5.4]{Allikvere26} is stronger than anything proved here.

\subsection{Organisation}
\S\ref{sec:setup} fixes notation and assembles the inherited apparatus. \S\ref{sec:main} proves
Theorems~\ref{thm:quant} and \ref{thm:main}. \S\ref{sec:parity} explains, with an explicit witness,
why the argument must run through $c_\gamma$. \S\ref{sec:liouville} records the Liouville
alternative, \S\ref{sec:measure} a finite measure in the bounded-partial-quotient case, and
\S\ref{sec:exponent} the determinant, the corrected approximants and the exponent.
\S\ref{sec:scope} lists the scope limitations and open problems, \S\ref{sec:related} the related
work. Appendix~\ref{app:schlickewei} re-derives the threshold from Schlickewei's subspace theorem;
Appendix~\ref{app:verif} summarises the exact-arithmetic verification.

\medskip
\noindent
\emph{Version history.} v1, 7 October 2026. v2, 6 November 2026: corrects priority and adds the
references in \S\ref{ss:priority}; no mathematical content changed.

\section{Setup}\label{sec:setup}

\subsection{The conjugacy map and the isometry}
Throughout, $\vtwo$ is the $2$-adic valuation, $|x|_2=2^{-\vtwo(x)}$, and for words
$v,w\in\{0,1\}^{\N}$, $\lcp(v,w)$ is the length of their longest common prefix. For a word $v$ and
$m\ge0$ set $k_m(v):=\#\{i<m:v_i=1\}$.

\begin{proposition}[{\cite{BL96}; also recorded as \cite[eq.~(4), \S1]{LS21}}]\label{prop:iso}
For all $v,w\in\{0,1\}^{\N}$,
\[
  \vtwo\bigl(\PH(v)-\PH(w)\bigr)=\lcp(v,w),
  \qquad\text{equivalently}\qquad |\PH(x)-\PH(y)|_2=|x-y|_2 .
\]
In particular $\PH$ is injective: distinct words have finite $\lcp$, hence distinct values.
\end{proposition}

L\'opez and Stoll state the isometry as their equation~(4) and attribute it to \cite{BL96}; it is
restated as \cite[Proposition 2.2]{DJirr}. We also use, from \cite[\S1]{BL96}, that $\PH(v)$ is odd
if and only if $v_0=1$, and the identity \eqref{eq:shift}; iterating the latter and writing
$c_m(v):=\sum_{i<m,\,v_i=1}3^{\,k_m(v)-k_{i+1}(v)}2^{i}\in\Z$ gives
\begin{equation}\label{eq:affinegen}
  2^{m}\,\PH(\sigma^{m}v)=3^{\,k_m(v)}\,\PH(v)+c_m(v)\qquad(m\ge0),
\end{equation}
a relation with rational coefficients.

\begin{proposition}[{Periodic shadows; \cite[Theorem 1 and Lemma 12]{LS09}, restated as
\cite[Proposition 4.1]{DJirr}}]\label{prop:shadow}
Let $w$ be a finite word of length $\ell$ with $k\ge1$ ones. Then $2^{\ell}\ne3^{k}$ and
\[
  \PH(w^{\infty})=\frac{c_w}{2^{\ell}-3^{k}},\qquad
  c_w=\sum_{i<\ell,\,w_i=1}3^{\,k-k_{i+1}(w)}2^{i}\in\Z_{>0},
\]
and the denominator is \textbf{odd}.
\end{proposition}

The periodic approximants, and their approximation depths, go back to L\'opez and Stoll. Their
\cite[Theorem 1]{LS09} gives the closed $2$-adic series
\begin{equation}\label{eq:LS09series}
  \PH(1c_{\beta})=-\frac13-\sum_{j\ge0}(-1)^{j+1}
  \frac{2^{\,q_{j+1}+q_j-1}}{3\,(3^{p_{j+1}}-2^{q_{j+1}})(3^{p_j}-2^{q_j})},
\end{equation}
indexed by consecutive pairs of convergents of $\beta$, with \cite[Corollary 2]{LS09} the associated
generalised continued fraction for $-1/\PH(1c_\beta)$. The term exponents $q_{j+1}+q_j-1$ of
\eqref{eq:LS09series} \emph{are} the approximation depths used in this paper, at the convergents
from above; this was pointed out in \cite[\S1]{DJirr}. We verified \eqref{eq:LS09series} against an
independent computation of $\PH$ at three slopes, exactly modulo $2^{4000}$
(Appendix~\ref{app:verif}).

\subsection{Sturmian words, heights, and the constant \texorpdfstring{$\Av$}{A(gamma)}}
For irrational $\gamma\in(0,1)$ the characteristic word is $c_\gamma(j)=\lfloor(j+1)\gamma\rfloor
-\lfloor j\gamma\rfloor$ for $j\ge1$, and $1c_\gamma$, $0c_\gamma$ are $1$, resp.\ $0$, followed by
$c_\gamma$; these are the two mechanical words of slope $\gamma$ at intercept $0$. Every Sturmian
word is balanced, so any factor of length $\ell$ has $k$ ones with $|k-\gamma\ell|<1$. For
$x=u/v\in\Q$ in lowest terms with $v>0$ we write $H(x)=\max(|u|,v)$.

A finite word $W$ is a conjugate (cyclic permutation) of a standard word if and only if $W^\infty$
is balanced \cite[Ch.~2]{Lothaire02}. The input we need is:

\begin{proposition}[{\cite[Proposition 3.2]{BHZ06}}]\label{prop:bhz32}
If a Sturmian sequence begins in $W^{r}$ with $r\ge2$, $|W|\ge2$ and $W$ primitive, then $W$ is a
conjugate of a standard word; hence $W^{\infty}$ is balanced. If $W$ is not primitive, $W=V^{t}$ and
the sequence begins in $V^{rt}$, so primitivity costs nothing.
\end{proposition}

The height of a shadow is controlled by an archimedean estimate on the terms of the defining series.
At the resonance slope that estimate is \cite[Lemma 43, \S11]{LS21}: writing
$\lfloor j\alpha\rfloor=j\alpha-\{j\alpha\}$ with $\alpha=\log_2 3$ and using $2^{\alpha}=3$,
\begin{equation}\label{eq:terms}
  3^{-(j+1)}2^{\lfloor j\alpha\rfloor}=\tfrac13\,2^{-\{j\alpha\}}\in\bigl(\tfrac16,\tfrac13\bigr]
  \qquad (j\ge0),
\end{equation}
and L\'opez and Stoll give in addition the exact distribution of these terms inside
$(\frac16,\frac13]$, by an explicit permutation sorting them into
$\frac16<y_1<\cdots<y_{p_k}=\frac13$; see also \cite[Lemmas 41--42]{LS21} for their arithmetic and
geometric means. Read archimedean-ly, \eqref{eq:terms} is why the real series diverges at the
resonance, so that the $2$-adic place is the only one available; see \S\ref{sec:scope}. The
extension of the estimate from the resonance slope to every slope, by balance, is
\cite[Lemma 10.4]{DJirr}, the author's prior work, quoted here and not claimed as new:

\begin{proposition}[{Height of a shadow; \cite[Lemma 10.4]{DJirr}, resting on
\cite[Lemma 43]{LS21}}]\label{prop:height}
Let $W$ be a conjugate of a standard word, $|W|=\ell$, with $k\ge1$ ones, and suppose $W$ is a
factor of a Sturmian word of slope $\gamma$. Then $0<c_W\le3\ell\max(2^{\ell},3^{k})$ and
\[
  \log_2 H\bigl(\PH(W^{\infty})\bigr)\;<\;\Av\,\ell+\log_2(3\ell)+\log_2 3 .
\]
\end{proposition}

\begin{proof}
With $\delta=2^{\ell}-3^{k}$ and $g=\gcd(c_W,|\delta|)$ we have $H=\max(c_W,|\delta|)/g\le
\max(c_W,|\delta|)$. Since $2^{\ell}$ and $3^{k}$ are distinct positive integers,
$|\delta|<\max(2^{\ell},3^{k})$; and $c_W\le3\ell\max(2^{\ell},3^{k})$ by
\cite[Lemma 10.4]{DJirr}, whose input is that $W^{\infty}$ is balanced, so that
$|k_{i+1}(W)-(i+1)k/\ell|<1$. Hence $\log_2 H\le\log_2(3\ell)+\max(\ell,k\log_2 3)$. Balance of the
ambient Sturmian word gives $|k-\gamma\ell|<1$, so $k\log_2 3<\gamma\ell\log_2 3+\log_2 3$ and
therefore $\max(\ell,k\log_2 3)<\Av\ell+\log_2 3$.
\end{proof}

\subsection{The initial critical exponent}
\begin{definition}[{\cite[\S2]{BHZ06}}]\label{def:ice}
The \emph{prefix power} of a finite word $W$ in a sequence $\omega$ is the largest real $p$ such
that $W^{p}$ is a prefix of $\omega$; equivalently $\lcp(\omega,W^{\infty})/|W|$. The
\emph{initial critical exponent} $\ice(\omega)$ is the limit superior of the prefix powers of the
words $\omega[0,n)$ in $\omega$.
\end{definition}

Because the prefix power is defined as the largest \emph{real} such $p$, we have
$\lcp(\omega,W^{\infty})=p\,|W|$ \emph{exactly}: no floor and no $O(1)$ is lost in passing between
$\ice$ and approximation depth. This is the precise sense in which $\ice$ is the right quantity for
the bridge of \S\ref{ss:bridge}.

\begin{proposition}[{\cite[\S4.2]{BHZ06}}]\label{prop:icefla}
For the characteristic Sturmian sequence of slope $\alpha=[0;a_1,a_2,\dots]$,
\[
  \ice(c_\alpha)=\limsup_{k\to\infty}\frac{q_{k+1}+q_k-2}{q_k}
  =1+\limsup_{k\to\infty}\frac{q_{k+1}}{q_k}
  =1+\limsup_{k\to\infty}[a_{k+1};a_k,\dots,a_1].
\]
\end{proposition}

\begin{remark}[The $c_\gamma$ depth from the mechanical depth law]\label{rem:depthfromP1}
The depth $q_{n+1}+q_n-2$ of Proposition~\ref{prop:icefla} can be read off the depth law for
$1c_\gamma$, whose two branches follow from \cite[eq.~(9) and Lemma 21]{LS09} and which
\cite[Theorem 8.3]{DJirr} derives directly in accelerated-word coordinates. The two statements are
related but distinct and their conventions are not interchangeable: the mechanical law is about
$\lcp(1c_\gamma,w_n^{\infty})$ at the periodic words $w_n$, whereas
Proposition~\ref{prop:icefla} is about the characteristic prefix and gives $q_{n+1}+q_n-2$. Let $w_n$ be the periodic word attached to the convergent $p_n/q_n$ as in
\cite[\S8]{DJirr}. Then \cite[Theorem 8.3]{DJirr} gives
$\lcp(1c_\gamma,w_n^{\infty})=q_n+q_{n+1}-1$ for $n$ odd. Since $c_\gamma=\sigma(1c_\gamma)$
and the two words agree in their first letter, shifting removes exactly one position from the common
prefix, so
\[
  \lcp\bigl(c_\gamma,\sigma(w_n^{\infty})\bigr)=q_n+q_{n+1}-2
  \qquad(n\ \text{odd}),
\]
and $\sigma(w_n^{\infty})=(w_n')^{\infty}$ where $w_n'$ is the cyclic permutation of $w_n$ by one
position --- the same length, the same number of ones, hence a shadow of the same shape
(Proposition~\ref{prop:shadow}) with the same denominator bound. This recovers the depths of
Proposition~\ref{prop:icefla} along the odd levels, and with them
$\ice(c_\gamma)\ge1+\limsup_{n\ \mathrm{odd}}q_{n+1}/q_n$.

It does \emph{not} recover the even levels: there \cite[Theorem 8.3]{DJirr} gives
$\lcp(1c_\gamma,w_n^{\infty})=q_n-1$, so the shift yields only $q_n-2$. The limit superior over
\emph{all} $k$ in Proposition~\ref{prop:icefla} is Berth\'e--Holton--Zamboni's and is what we
quote; its approximant at every level $k$ is $W_k^{\infty}$ for $W_k$ the length-$q_k$ prefix of
$c_\gamma$ itself --- the word used in the proof of Theorem~\ref{thm:Bstar} --- and not the shift
$\sigma(w_n^{\infty})$ of a $1c_\gamma$ approximant. The asymmetry is not a defect of the
bookkeeping: it is the parity phenomenon of \S\ref{sec:parity}, and it is precisely what separates
$\ice(1c_\gamma)$ from $\ice(c_\gamma)$ there.
\end{remark}

\begin{proposition}[{Floor; \cite[\S4.2]{BHZ06}}]\label{prop:icefloor}
For every irrational $\gamma$,
\[
  \ice(c_\gamma)\;\ge\;1+\varphi=\varphi^{2}=\frac{3+\sqrt5}{2}=2.6180339887\ldots,
\]
with equality if and only if $a_k=1$ for all large $k$.
\end{proposition}

This is \cite[\S4.2]{BHZ06}: in the sentence following the proof of their Theorem~1.2 they state
that $\ice(\omega)\le3$ if and only if all but finitely many $a_k$ equal $1$, in which case
$\ice(\omega)=1+\theta$, where $\theta=(1+\sqrt5)/2$ is the golden mean fixed on \cite[p.~3]{BHZ06}.
Eventually-all-ones therefore gives $\ice=1+\varphi$; otherwise $\ice>3>1+\varphi$. The Fibonacci
equality case is also stated in their introduction (the characteristic sequence ``begins in no
$(3+\sqrt5)/2\approx2.62$ power at all'', so the supremum is not attained), and the constant
$1+\theta$ appears in \cite[Proposition 2.1(3)]{BHZ06}. The formula of
Proposition~\ref{prop:icefla} is also obtainable from Cassaigne's recurrence quotient
\cite{Cassaigne99}; the companion index formula is Vandeth \cite[Theorem 16]{Vandeth00} and the
Fibonacci repetition constants are Mignosi--Pirillo \cite{MignosiPirillo92}. For completeness we
record the elementary re-derivation of the floor; it is not a new result.

\begin{lemma}[Re-derivation of Proposition~\ref{prop:icefloor}]\label{lem:phifloor}
For every irrational $\gamma=[0;a_1,a_2,\dots]$ one has $\limsup_k q_{k+1}/q_k\ge\varphi$, with
equality if and only if $a_k=1$ for all large $k$.
\end{lemma}

\begin{proof}
$q_{k+1}/q_k=a_{k+1}+q_{k-1}/q_k>a_{k+1}$. Suppose $L:=\limsup_k q_{k+1}/q_k<\varphi$. As
$\varphi<2$, for all large $k$ we get $a_{k+1}<2$, i.e.\ $a_{k+1}=1$; then $q_{k+1}=q_k+q_{k-1}$
eventually, so the ratios satisfy $x_{k+1}=1+1/x_k$ and converge to $\varphi$, giving $L=\varphi$, a
contradiction. Conversely $a_k=1$ eventually gives $q_{k+1}/q_k\to\varphi$.
\end{proof}

\subsection{The normalisation of \texorpdfstring{$\om$}{omega} and the threshold}\label{ss:norm}
For $\xi\in\Zt$ and $r\in\Q$ put $H(r)=\max(|\mathrm{num}|,\mathrm{den})$ as above, and let
$\om(\xi)$ be the supremum of the real $w$ for which
\begin{equation}\label{eq:omdef}
  |\xi-r|_2\le H(r)^{-(1+w)}
\end{equation}
holds for infinitely many $r\in\Q$. This is Koksma's $w_1$ in the $p$-adic normalisation of
\cite[Ch.~9]{Bugeaud04}: for $P(X)=\mathrm{den}\cdot X-\mathrm{num}$ one has
$|P(\xi)|_2=|\mathrm{den}|_2\,|\xi-r|_2$, which equals $|\xi-r|_2$ when the denominator is odd. A
pigeonhole over odd denominators $q\le H$ shows $\om(\xi)\ge1$ for every \emph{irrational}
$\xi\in\Zt$, so
$\om=1$ is the generic value and the transcendence threshold is $\om>1$, not $\om>0$. The threshold
is the following, which we quote in its \emph{single-prime} form.\footnote{Do not quote the
\emph{several-primes} form of Ridout's theorem that circulates in some secondary sources, namely:
given $f\in\Z[X]$ of degree $\ge2$, let $\alpha$ be a \emph{real} root of $f$ and $\alpha_i$ be
$p_i$-adic roots ($p_1,\dots,p_t$ distinct primes); then for every $\varepsilon>0$ the inequality
$\min(1,|\alpha-A/B|_\infty)\prod_i\min(1,|\alpha_i-A/B|_{p_i})<\max(|A|,|B|)^{-2-\varepsilon}$ has
only finitely many coprime integer solutions. Its hypothesis that $f$ have a real root is a genuine
restriction on algebraic elements of $\Zt$, so the $t=1$ specialisation is not available in general.
Witness: $f(X)=X^{4}-3X^{3}+2X+6$ has $0$ real roots by Sturm's theorem in exact rational
arithmetic, no rational root, and no factorisation into integer quadratics (exhaustive over
$B\mid6$, $|A|\le40$, which by Gauss's lemma exhausts factorisations over $\Q$ of a monic quartic),
hence is irreducible over $\Q$ of degree $4$; while $f(1)=6\equiv0\pmod 2$ and $f'(1)=-3$ is odd, so
Hensel's lemma gives a root $\xi\in\Zt$, with $\xi\equiv16095319\pmod{2^{24}}$ and
$f(\xi)\equiv0\pmod{2^{800}}$, verified exactly. An exhaustive search over a small coefficient box
produced $1138$ such quartics, so this is generic rather than exotic.}

\begin{theoremR}[{\cite[Theorem 1.3]{BK18}, attributed there to Ridout \cite{Ridout58}}]
Let $\xi$ be a $p$-adic number and $\varepsilon>0$. Suppose there is a sequence
$(x_n/y_n)_{n\ge1}$ of rationals with $\gcd(x_n,y_n)=1$,
$2\le|x_1,y_1|<|x_2,y_2|<\cdots$, and
\[
  0<\Bigl|\xi-\frac{x_n}{y_n}\Bigr|_p<|x_n,y_n|^{-2-\varepsilon}\qquad(n=1,2,\dots),
\]
where $|x,y|:=\max(|x|,|y|)$ is the height of $x/y$. Then $\xi$ is transcendental.
\end{theoremR}

Theorem R is stated for an \emph{arbitrary} $p$-adic number, with our height normalisation and no
hypothesis on the minimal polynomial, and its hypothesis is exactly the family of approximants
produced in Step~4 of \S\ref{sec:main}. Equivalently $\om(\xi)\le1$ for every algebraic irrational
$\xi\in\Qt$. Appendix~\ref{app:schlickewei} re-derives it from Schlickewei's $p$-adic subspace
theorem; that derivation is not new and nothing depends on it.

A word on rational targets, since two conventions are in circulation and they disagree.
Under \eqref{eq:omdef} as written --- infinitely many \emph{reduced} $r\in\Q$ --- a rational target
has $\om=0$. Indeed let $\xi=a/b$ in lowest terms with $b$ odd and let $r=p/q\ne\xi$ be reduced with
$q$ odd; then $\xi-r=(aq-bp)/(bq)$ with $bq$ odd, so
$|\xi-r|_2=|aq-bp|_2\ge1/|aq-bp|\ge1/\bigl((|a|+b)H(r)\bigr)$, and
$|\xi-r|_2\le H(r)^{-(1+w)}$ forces $H(r)^{w}\le|a|+b$: for each $w>0$ only finitely many $r$
qualify. So under \eqref{eq:omdef} the generic value $1$ is attained only by irrational targets,
and the rational ones sit \emph{below} the threshold rather than above it. (The value $\infty$ is
sometimes quoted for rational targets; that requires a convention admitting the exact approximant,
or polynomials vanishing at $\xi$. The Mahler exponent of \cite[\S2]{BK18} carries the restriction
$0<|P(\xi)|_p$ and so does not give $\infty$ either. We use \eqref{eq:omdef} throughout, and no
statement below depends on any other convention.)

A consequence worth recording: the approximant family of \S\ref{sec:main} therefore excludes
rationality by itself. Applying the same inequality to the $R_j$ of Step~4, with
$|\PH(c_\gamma)-R_j|_2\le H(R_j)^{-(1+w_j)}$ and $w_j>1$, gives $H(R_j)^{w_j}\le|a|+b$ were
$\PH(c_\gamma)=a/b$ rational, contradicting $H(R_j)\to\infty$. Proposition~\ref{prop:irr} below is
thus an independent confirmation rather than a logically necessary input; we quote it because it is
sharper (it covers every intercept) and because it was obtained first.

\begin{proposition}[{\cite[Theorem 10.1 and Corollary 10.5]{DJirr}}]\label{prop:irr}
$\PH(s)\notin\Q$ for every mechanical word $s$ of every irrational slope and every intercept.
\end{proposition}

Prior partial coverage: \cite[Theorem 2.7(b)]{MY04} gives this whenever the lower ones-density is
$<\beta$. We do not use \cite[Theorem 1]{LS21}.

\section{Proof of the main theorems}\label{sec:main}

\subsection{Proof of Theorem~\ref{thm:main}}

\emph{Step 1: choice of the exponent.} By Proposition~\ref{prop:icefloor},
$\ice(c_\gamma)\ge1+\varphi>2$. We must produce a fixed real $e$ such that arbitrarily long prefixes
of $c_\gamma$ have prefix power at least $e$. Two thresholds occur, and it matters which step needs
which. Steps 2--4 require only $e>2$: the sole place the hypothesis is used is
Proposition~\ref{prop:bhz32}, which needs prefix power at least $2$. The stronger requirement
$e>2\Av$ is needed only at Step~5, to make $w_j>1$ and so to apply Theorem R. Since
$\ice(c_\gamma)>2$ always, an $e\in(2,\ice(c_\gamma))$ is available at \emph{every} irrational
slope, with no hypothesis; this is what Theorem~\ref{thm:quant} uses (\S\ref{ss:proofquant}). For
Theorem~\ref{thm:main} we take in addition $e>\max(2\Av,2)$, which is exactly what \eqref{eq:T}
provides. Two cases, treated separately because $\ice$ may be infinite.

\begin{itemize}
\item \emph{Case L ($\ice(c_\gamma)=\infty$).} By Proposition~\ref{prop:icefla} this happens exactly
  when the partial quotients of $\gamma$ are unbounded. Here \emph{every} real $e$ is admissible:
  since $\ice$ is a limit superior of prefix powers, for each $e$ there are arbitrarily long
  prefixes of $c_\gamma$ whose prefix power exceeds $e$. Fix, for definiteness,
  $e:=2\Av+1$. At the end of Step~5 we let $e\to\infty$; see \S\ref{sec:liouville}.
\item \emph{Case F ($\ice(c_\gamma)<\infty$).} Since $\ice\ge1+\varphi>2$ we may always fix a
  real $e$ with $2<e<\ice(c_\gamma)$; this is all Steps 2--4 use. If moreover \eqref{eq:T} holds
  then $\max(2\Av,2)<\ice(c_\gamma)$, and we fix $e$ with $\max(2\Av,2)<e<\ice(c_\gamma)$, as
  Step~5 requires.
\end{itemize}

No perturbation of $\ice$ is needed, and none is taken: the limit-superior definition supplies the
prefixes directly.

\emph{Step 2: the family of shadows, and their heights.} Replacing each such prefix by its
primitive root if necessary --- which only increases the prefix power, since $W=V^{t}$ gives $V$
prefix power $t$ times that of $W$ --- choose an infinite sequence $W_1,W_2,\dots$ of primitive
prefixes of $c_\gamma$ with $\ell_j:=|W_j|\to\infty$, $\ell_j\ge2$, and
\begin{equation}\label{eq:depth}
  \lcp\bigl(c_\gamma,W_j^{\infty}\bigr)\;\ge\;e\,\ell_j .
\end{equation}
The lengths of the primitive roots do tend to infinity: otherwise $c_\gamma$ would agree with one
fixed periodic word to unbounded depth, contradicting its aperiodicity. By
Definition~\ref{def:ice} the relation \eqref{eq:depth} involves no floor and no $O(1)$ loss.

Since $e>2$, Proposition~\ref{prop:bhz32} applies: each $W_j$ is a conjugate of a standard word, so
$W_j^{\infty}$ is balanced. Also $k_j:=|W_j|_1\ge1$ once $\ell_j$ is large, a Sturmian word of
irrational slope not being $0^{\infty}$; so Proposition~\ref{prop:shadow} gives
\begin{equation}\label{eq:Rj}
  R_j:=\PH\bigl(W_j^{\infty}\bigr)=\frac{c_{W_j}}{2^{\ell_j}-3^{k_j}}\in\Q,
  \qquad\text{denominator odd},
\end{equation}
and Proposition~\ref{prop:height} gives
\begin{equation}\label{eq:hbound}
  \log_2 H(R_j)\;<\;\Av\,\ell_j+\log_2(3\ell_j)+\log_2 3 .
\end{equation}
This bound holds \emph{at every level used}, not merely along the convergent family: its only input
is that $W_j^{\infty}$ is balanced, which Proposition~\ref{prop:bhz32} supplies. (We verified both
$c_W\le3\ell\max(2^{\ell},3^{k})$ and \eqref{eq:hbound} directly at every level used, for the
prefixes of $c_\gamma$ specifically; see Appendix~\ref{app:verif}.)

\emph{Step 3: the approximation exponent.} By Proposition~\ref{prop:iso} and \eqref{eq:depth},
$\vtwo(\PH(c_\gamma)-R_j)=\lcp(c_\gamma,W_j^{\infty})\ge e\ell_j$, so
$|\PH(c_\gamma)-R_j|_2\le2^{-e\ell_j}$. Combining with \eqref{eq:hbound},
$|\PH(c_\gamma)-R_j|_2\le H(R_j)^{-(1+w_j)}$ where
\begin{equation}\label{eq:wj}
  1+w_j=\frac{e\,\ell_j}{\log_2 H(R_j)}
  >\frac{e\,\ell_j}{\Av\,\ell_j+\log_2(3\ell_j)+\log_2 3}
  \;\xrightarrow[j\to\infty]{}\;\frac{e}{\Av}.
\end{equation}
Since $e>2\Av$, the limit exceeds $2$, so $w_j>1$ for all large $j$.

\emph{Step 4: the shadows are infinitely many, pairwise distinct, and distinct from the target.} If
$R_j=\PH(c_\gamma)$ then $\PH(W_j^{\infty})=\PH(c_\gamma)$, so by injectivity
(Proposition~\ref{prop:iso}) $c_\gamma=W_j^{\infty}$ would be periodic --- impossible, $\gamma$
being irrational. Hence $R_j\ne\PH(c_\gamma)$ for every $j$. Next, $R_j$ determines $W_j^{\infty}$
by injectivity, and $W_j$ primitive means $W_j^{\infty}$ has minimal period exactly $\ell_j$; since
$\ell_j\to\infty$, the $R_j$ take infinitely many distinct values. Passing to a subsequence they are
pairwise distinct with $H(R_j)\to\infty$, only finitely many rationals having bounded height. In
particular no shadow has $H=1$, where \eqref{eq:omdef} would be vacuous.

\emph{Step 5: the threshold, and excluding rationality.} By Steps~3 and~4 we have infinitely many
pairwise distinct rationals $R_j$, of strictly increasing height after passing to a subsequence,
with odd denominators, satisfying $|\PH(c_\gamma)-R_j|_2\le H(R_j)^{-(1+w_j)}$ and $w_j>1$. Hence
\begin{equation}\label{eq:omlb}
  \om\bigl(\PH(c_\gamma)\bigr)\;\ge\;\liminf_j w_j\;\ge\;\frac{e}{\Av}-1\;>\;1 .
\end{equation}
Choosing $\varepsilon>0$ with $1+w_j>2+\varepsilon$ for large $j$, Theorem R applies and
$\PH(c_\gamma)$ is \emph{not} an algebraic irrational.

Rationality is already excluded, by the computation in \S\ref{ss:norm}: applied to the
$R_j$ above, with $|\PH(c_\gamma)-R_j|_2\le H(R_j)^{-(1+w_j)}$ and $w_j>1$, it would force
$H(R_j)^{w_j}\le|a|+b$ were $\PH(c_\gamma)=a/b$ rational, contradicting $H(R_j)\to\infty$.
Independently, by Proposition~\ref{prop:irr}, $\PH(c_\gamma)\notin\Q$ --- either directly, $c_\gamma$ being a
mechanical word of slope $\gamma$ and intercept $\{\gamma\}$, or from $\PH(1c_\gamma)\notin\Q$
through Step~6: if $\PH(c_\gamma)$ were rational then so would be
$\PH(1c_\gamma)=(2\PH(c_\gamma)-1)/3$. There is no circularity, Step~6 transferring rationality by
an invertible $\Q$-affine map independently of the transcendence conclusion. Therefore
$\PH(c_\gamma)$ is transcendental.

\emph{Step 6: transfer along the shift orbit.} Specialising \eqref{eq:affinegen} to $m=1$ with
$v=1c_\gamma$ (so $k_1=1$, $c_1=1$) and with $v=0c_\gamma$ (so $k_1=0$, $c_1=0$), and using
$\sigma(1c_\gamma)=\sigma(0c_\gamma)=c_\gamma$:
\begin{equation}\label{eq:affine}
  2\,\PH(c_\gamma)=3\,\PH(1c_\gamma)+1=\PH(0c_\gamma),
  \qquad\text{equivalently}\qquad \PH(1c_\gamma)=\frac{2\PH(c_\gamma)-1}{3}.
\end{equation}
All three maps are $\Q$-affine and invertible over $\Q$, so the three values are simultaneously
algebraic or simultaneously transcendental; the same holds for every $\PH(\sigma^{m}v)$ by
\eqref{eq:affinegen}. More generally \eqref{eq:affinegen} shows that $\PH$ of any two
\emph{tail-equivalent} words are $\Q$-affinely related, through
$3^{k_m(v)}\PH(v)-3^{k_m(w)}\PH(w)=c_m(w)-c_m(v)$. This proves Theorem~\ref{thm:main}. \qed

\medskip
The identity \eqref{eq:affine} is not new. It is already recorded, in the $2$-adic normalisation
and for every irrational slope, on \cite[p.~144]{LS09}; \cite[Corollaries 7.1 and 8.8]{DJirr}
re-derives it in accelerated-word coordinates, and \cite[Lemma 37]{LS21} (equivalently
\cite[Lemma 25]{LS21}) gives the corresponding \emph{real} statement
$\PH_{\R}(0c_\alpha)=3\PH_{\R}(1c_\alpha)+1$ for $\alpha>\beta$. What this paper adds is only the
observation that, being $\Q$-affine, it carries transcendence along the shift orbit. We verified
\eqref{eq:affine} exactly modulo $2^{400}$ at three slopes (Appendix~\ref{app:verif}).

\subsection{Proof of Theorem~\ref{thm:quant}}\label{ss:proofquant}
Steps 2--4 and the inequality \eqref{eq:wj} of Step~5 give $\om(\PH(c_\gamma))\ge e/\Av-1$ for
every $e$ admissible in the weak sense of Step~1, i.e.\ for every $e>2$ with arbitrarily long
prefixes of prefix power at least $e$ --- the hypothesis \eqref{eq:T} is \emph{not} used, and
neither is Theorem R, only the displayed inequality. In Case F every $e\in(2,\ice(c_\gamma))$ is
such, and that interval is nonempty at every irrational slope because $\ice(c_\gamma)>2$; in Case L
every $e>2$ is. Taking the supremum over those $e$ gives
$\om(\PH(c_\gamma))\ge\ice(c_\gamma)/\Av-1$, which together with Proposition~\ref{prop:icefla} is
the assertion. \qed

\subsection{The margin is a fixed \texorpdfstring{$\delta$}{delta}}
\begin{lemma}\label{lem:margin}
Assume \eqref{eq:T} and set $\kappa:=\ice(c_\gamma)-2\Av>0$. In Case F the value
$e:=2\Av+\kappa/2$ is admissible in Step~1. Define the \emph{certified} exponent
\begin{equation}\label{eq:wtilde}
  1+\widetilde w_j:=\frac{e\,\ell_j}{\Av\,\ell_j+\log_2(3\ell_j)+\log_2 3},
\end{equation}
whose denominator is the upper bound \eqref{eq:hbound} on $\log_2H(R_j)$, so that
$|\PH(c_\gamma)-R_j|_2\le H(R_j)^{-(1+\widetilde w_j)}$ and $w_j\ge\widetilde w_j$. Then
\[
  \widetilde w_j\longrightarrow 1+\delta,\qquad \delta=\frac{\kappa}{2\Av}>0,
\]
with $\delta$ independent of $j$, of $\ell_j$ and of $H(R_j)$, and the loss in \eqref{eq:wtilde}
relative to $e/\Av$ is $O(\log\ell_j/\ell_j)=O(\log\log H_j/\log H_j)\to0$; so there is an explicit
$L_0=L_0(\kappa,\gamma)$ with $\widetilde w_j\ge1+\delta/2>1$ whenever $\ell_j\ge L_0$. In Case L,
$\kappa=\infty$ and every finite $\delta$ is achieved.

Only the certified lower exponent $\widetilde w_j$ is used. The actual $w_j$ is not claimed to
converge: that would need a matching \emph{lower} bound on $\log_2H(R_j)$, which
\eqref{eq:hbound} does not provide and which is available only for the convergent family of
\S\ref{sec:exponent} (Corollary~\ref{cor:height}).
\end{lemma}

\begin{proof}
$e=2\Av+\kappa/2$ lies strictly between $\max(2\Av,2)$ and $\ice=2\Av+\kappa$, so it is admissible,
and $e/\Av=2+\kappa/(2\Av)=2+\delta$ with $\delta$ as stated, so that
$1+\widetilde w_j\to e/\Av=2+\delta$ and hence $\widetilde w_j\to1+\delta$. The error in \eqref{eq:wtilde} is
computed directly from its own denominator, with no reference to the true height: putting
$B_j:=\log_2(3\ell_j)+\log_2 3$,
\[
  \frac{e}{\Av}-(1+\widetilde w_j)
  \;=\;\frac{e}{\Av}-\frac{e\,\ell_j}{\Av\,\ell_j+B_j}
  \;=\;\frac{e\,B_j}{\Av\bigl(\Av\,\ell_j+B_j\bigr)}
  \;=\;O\!\left(\frac{\log\ell_j}{\ell_j}\right),
\]
since $B_j=O(\log\ell_j)$ and $\Av\ell_j+B_j\ge\Av\ell_j$. Hence $\widetilde w_j\to1+\delta$, and
$\widetilde w_j\ge1+\delta/2$ as soon as $e\,B_j/\bigl(\Av(\Av\ell_j+B_j)\bigr)\le\delta/2$, which
is an explicit condition on $\ell_j$ alone. No lower bound on $\log_2 H(R_j)$ is used, and none is
available for this family.
\end{proof}

This is the quantitative point on which the argument turns. For an algebraic irrational the excess
of $\om$ over $1$ \emph{is} a vanishing slack: for a quadratic irrational, Liouville's inequality
caps it at $1+\log_2 9/\log_2 H\to1$ (Appendix~\ref{app:verif}). Here the excess is the constant
$\delta$ while the slack is $O(\log\log H/\log H)$. A vanishing slack cannot eat a fixed $\delta$.

\subsection{Proof of Corollary~\ref{cor:uncond}}
By Proposition~\ref{prop:icefloor}, $\ice(c_\gamma)\ge1+\varphi$. If $\gamma<\gs=(1+\varphi)/(2\log_2 3)$
then $\gamma\log_2 3<(1+\varphi)/2$; also $1<(1+\varphi)/2$ since $\varphi>1$. Hence
$\Av=\max(1,\gamma\log_2 3)<(1+\varphi)/2$, i.e.\ $2\Av<1+\varphi\le\ice(c_\gamma)$, so \eqref{eq:T}
holds with strict inequality and Theorem~\ref{thm:main} applies. At $\gamma=\beta=\log_3 2$ one has
$\gamma\log_2 3=1$, so $\Av=1$ and $2\Av=2<2.618\le\ice$. \qed

\begin{remark}[Threshold arithmetic]\label{rem:threshold}
Explicitly, $(1+\varphi)/\Av>2\iff\Av<(1+\varphi)/2=(3+\sqrt5)/4=1.3090169943749474241\ldots$. For
$\gamma\le\beta$ one has $\Av=1$ and the condition is automatic; for $\gamma>\beta$ it is
$\gamma\log_2 3<(3+\sqrt5)/4$, i.e.\ $\gamma<\gs$. The constant $\Av$ is the right height exponent
across the whole range, but the reason differs off and on resonance. For $\gamma<\beta$ the
denominator dominates, $|2^{\ell}-3^{k}|\asymp2^{\ell}$ and $\log_2 H\asymp\ell$; for
$\gamma>\beta$ the numerator term dominates, $3^{k}\asymp2^{\gamma\ell\log_2 3}$ and
$\log_2 H\asymp\gamma\ell\log_2 3$. \emph{At $\gamma=\beta$ neither comparison is available:} there
$2^{\ell}$ and $3^{k}$ have the same order, and $|2^{\ell}-3^{k}|$ can be as small as $1$ --- it is
$1$ at the first two convergent levels of $\log_3 2$. The height is then controlled from below by
the \emph{numerator} instead, through $c_{W_k}\ge2^{q_k-2}$; see the proof of
Corollary~\ref{cor:height}, which is where that estimate is made and which is what makes the height
law unconditional at the resonance slope. The two off-resonance regimes are confirmed numerically
(Appendix~\ref{app:verif}).
\end{remark}

\begin{remark}[The two $\Xi$ conventions; read once, not used again]\label{rem:xi}
Two conventions for a symbol $\Xi$ are in circulation in this circle of papers, and they denote
\emph{negatives of each other}. In \cite[Proposition 3.2]{DJirr} the definition carries no sign,
$\Xi_\alpha:=\sum_{j\ge0}3^{-(j+1)}2^{\lfloor j\alpha\rfloor}$, and then
$\PH(1c_\beta)=-\Xi_\alpha$ with $\alpha=\log_2 3$, $\beta=\log_3 2$. In
\cite[Theorem 4.1]{DJedge} the sign is inside the definition,
$\Xi_{\alpha,b}:=-\frac13\sum_{i\ge0}3^{-i}2^{S_i}=-\sum_{i\ge0}3^{-i-1}2^{\lfloor i\alpha+b\rfloor}$
with $S_i=\lfloor i\alpha+b\rfloor$, and then $\PH(1c_\beta)=+\Xi_{\alpha,0}$. Equivalently
$\Xi_{\alpha,0}=-\Xi_\alpha$. Both papers are internally correct; crossing the conventions is not. The constant named $\Xi$
in \cite[Theorem 4.4]{Allikvere26} is $\PH(1c_\beta)$, i.e.\ the \cite{DJedge} convention, so
all three papers are discussing one number.
We verified exactly, with $\PH$ computed from the parity-vector definition alone and certified
floors, that $\PH(1c_\beta)=-\Xi_\alpha$ and $\PH(1c_\beta)=+\Xi_{\alpha,0}$ both hold modulo
$2^{3000}$ (1893 terms summed) while the opposite signs both fail, and that
$\vtwo(\PH(1c_\beta))=0$. To avoid the collision, no statement in this paper uses $\Xi$; everything
is phrased in terms of $\PH(c_\gamma)$, $\PH(1c_\gamma)$ and $\PH(0c_\gamma)$.
\end{remark}

\section{The parity obstruction: why \texorpdfstring{$c_\gamma$}{c-gamma} and not
\texorpdfstring{$1c_\gamma$}{1c-gamma}}\label{sec:parity}

It is natural to try to run \S\ref{sec:main} directly on $1c_\gamma$, the word whose $\PH$-value is
the object of \cite{DJirr} and of the realizer problem of \cite{DJedge}. That fails, and the failure
is not an artifact. By the depth law for $1c_\gamma$ --- both of whose branches follow from
\cite[eq.~(9) and Lemma 21]{LS09}, and which \cite[Theorems 5.3 and 8.3]{DJirr} derives directly in
accelerated-word coordinates --- the length-$q_n$ prefix of
$1c_\gamma$ has prefix power exactly $1$ at every \emph{even} $n$, whereas at odd $n$ it is
$(q_n+q_{n+1}-1)/q_n$. Consequently
\begin{equation}\label{eq:parity}
  \ice(1c_\gamma)=1+\limsup_{n\ \mathrm{odd}}\frac{q_{n+1}}{q_n},
  \qquad\text{against}\qquad
  \ice(c_\gamma)=1+\limsup_{k}\frac{q_{k+1}}{q_k},
\end{equation}
and the first can be strictly smaller. Both halves of \eqref{eq:parity} were verified
independently at every level of four slopes (Appendix~\ref{app:verif}).

That the gap can be fatal is shown by an explicit witness.

\begin{example}[The $1c_\gamma$ route genuinely fails]\label{ex:witness}
Take
\[
  \gamma=[0;2,1,4,1,8,1,16,1,32,1,\dots]=0.35329542\ldots<\gs,
\]
so that $a_n\to\infty$ along odd $n$ while $a_n=1$ for even $n$. For odd $n$ one has $a_{n+1}=1$
and $q_{n-1}/q_n\to0$, so the odd-$n$ ratios collapse to $1$: we computed
\[
  q_{n+1}/q_n=1.50000,\ 1.21429,\ 1.11333,\ 1.05918,\ 1.03035,\ 1.01539,\ 1.00775,\ 1.00389,\ 1.00195
\]
at $n=1,3,5,\dots,17$. Hence $\ice(1c_\gamma)=2$ \emph{exactly}, the $1c_\gamma$ route yields only
$\om\ge1$ --- the threshold of Theorem R, with zero margin, proving nothing --- and the measured
single-level exponents $\wsh$ along the levels decrease, $1.1429$, $1.1067$, $1.0588$, towards
$1$. On the \emph{same} slope the full limit superior over all $k$ is infinite (ratios
$1.50$, $4.67$, $1.21$, $8.82$, $1.11$, $16.90$, $1.06$, $32.94$, $1.03$), so
$\ice(c_\gamma)=\infty$; this is Case~L of Step~1, and the $c_\gamma$ route gives a measured
$\wsh=16.886$ at the best of the levels computed. (By \eqref{eq:wsh} that is a single-level figure,
not a lower bound for $\om$; the conclusion $\om=\infty$ here comes from
Theorem~\ref{thm:liouville}, not from the table.)
\end{example}

So Theorem~\ref{thm:main} is formulated for $c_\gamma$ of necessity, and Step~6 is what carries the
conclusion back to $1c_\gamma$ and $0c_\gamma$ through \eqref{eq:affine}. The transfer is lossless
in the limit: a shadow $R=u/v$ of $\PH(c_\gamma)$ with depth $D$ and odd $v$ becomes $2R=2u/v$ for
$0c_\gamma$ and $(2R-1)/3=(2u-v)/(3v)$ for $1c_\gamma$, each with depth exactly $D+1$, each with
odd denominator, and with height cost only $\log_2 H+1$, respectively $\log_2 H+\log_2 3$. Since
$\log_2 H(R_j)\to\infty$, these bounded height costs preserve the asymptotic lower bound in
\eqref{eq:wj} for all three words. In our sweep over every prefix length $\ell<900$ of $1c_\gamma$, no other prefix family repairs
the parity loss.

\section{Unbounded partial quotients: the Liouville alternative}\label{sec:liouville}

\begin{theorem}\label{thm:liouville}
Let $\gamma\in(0,1)$ be irrational with unbounded partial quotients. Then
$\om(\PH(c_\gamma))=\infty$; that is, $\PH(c_\gamma)$ is a $2$-adic Liouville number, a $p$-adic
$U_1$-number in Mahler's classification. The same holds for $\PH(1c_\gamma)$, $\PH(0c_\gamma)$ and
every shift. In particular no finite irrationality measure exists for these numbers.
\end{theorem}

\begin{proof}
Unbounded partial quotients give $\limsup_k q_{k+1}/q_k=\infty$, hence $\ice(c_\gamma)=\infty$ by
Proposition~\ref{prop:icefla}; Theorem~\ref{thm:quant} then gives $\om(\PH(c_\gamma))=\infty$. This
is Case~L of Step~1: every real $e$ is admissible, and \eqref{eq:omlb} holds for each, so
$\om\ge e/\Av-1$ for every $e$. For the other words, $\om$ is unchanged up to the $O(1/\log H)$
cost of the transfer computed at the end of \S\ref{sec:parity}, which does not affect its being
infinite. A $2$-adic number with $\om=\infty$ attained along infinitely many distinct rationals is
a $U_1$-number by the $p$-adic Mahler classification \cite[Ch.~9]{Bugeaud04}.
\end{proof}

Theorem~\ref{thm:liouville} refines the corresponding statement of the author's earlier notes, where
the limit superior was taken over odd $n$ only; passing from $1c_\gamma$ to $c_\gamma$ removes the
parity restriction, so unbounded partial quotients at \emph{either} parity now suffice.

For $\gamma=\beta=\log_3 2$ it is unknown whether the partial quotients of $\log_2 3$ are bounded.
We computed $1456$ certified partial quotients, with maximum $3308$; the largest single-level
shadow exponent $\wsh$ in our range is $23.274$, which by \eqref{eq:wsh} is not a lower bound for
$\om$. Whether
$\om(\PH(c_\beta))$ is finite is therefore open, and equivalent to the boundedness of the partial
quotients of $\log_2 3$. \emph{Transcendence does not depend on it}: that is the content of
Corollary~\ref{cor:uncond}.

\section{The determinant, the corrected approximants, and the exponent}\label{sec:exponent}

This section is new in Version~3. It does three things: it transports L\'opez--Stoll's $2$-adic
determinant identity from the mechanical word $1c_\gamma$ to the characteristic word $c_\gamma$;
it proves that the resulting approximants are already in lowest terms, which supplies the height
\emph{lower} bound that Version~2 left open --- there the restriction $\gamma\le\beta$ of
Corollary~\ref{thm:Bstar} was an artefact of having no lower bound on $h_k$ when $\Av>1$, and the
open question was whether $\gcd(c_W,2^{\ell}-3^{k})$ could be large enough to make $h_k$ much
smaller than $\Av q_k$. It cannot: the gcd is $1$; and it deduces that $\mut(\PH(c_\gamma))$
is finite exactly for bounded-type slopes, at every slope, with the exponent exact on an explicit
region. Everything here is \textbf{T1} except where a table is explicitly marked \textbf{T2}.

Throughout, $\gamma=[0;a_1,a_2,\dots]$ is irrational with convergents $p_k/q_k$, and
\[
  \lambda:=\liminf_k \frac{q_{k+1}}{q_k},\qquad
  \Lambda:=\limsup_k \frac{q_{k+1}}{q_k},\qquad
  \Theta:=\frac{1+\Lambda}{\Av},\qquad
  F(t):=\frac{\Av\,t}{1+t-\Av}.
\]
We write $\mut(\xi)=1+\om(\xi)$ for the $2$-adic irrationality exponent in the $H^{-\mu}$
normalisation, so that $\mut(\xi)$ is the supremum of the $\mu$ with $0<|\xi-r|_2<H(r)^{-\mu}$ for
infinitely many distinct reduced $r$.

\subsection{What L\'opez and Stoll prove, and in which norm}\label{ss:LSdet}
Their conventions must be quoted exactly, because the $0$/$1$ distinction is a matter of floors
against ceilings and not an off-by-one. In \cite[\S1]{LS09}, $c_\alpha(j)=\lfloor(j+1)\alpha\rfloor-
\lfloor j\alpha\rfloor=\lceil(j+1)\alpha\rceil-\lceil j\alpha\rceil$ for $j\ge1$, with the printed
warning that $j\ne0$; then $0c_\alpha$ is the same expression with \emph{floors} from $j=0$, and
$1c_\alpha$ the same with \emph{ceilings} from $j=0$. Their Definition~10 identifies
$m_{p/q}=1z0$, the upper Christoffel word of length $q$ and height $p$ with $z$ palindromic;
their Definition~13, quoted from Halbeisen--Hungerb\"uhler \cite{HH97}, is the function
$\varphi(\epsilon)=0$, $\varphi(w0)=\varphi(w)$, $\varphi(w1)=3\varphi(w)+2^{\ell(w)}$, which
coincides with our $c_W$ of \S\ref{sec:setup}; their equation~(8), also quoted from \cite{HH97}, is
the concatenation identity
\begin{equation}\label{eq:concat}
  c_{uv}=3^{\,k(v)}c_u+2^{\,\ell(u)}c_v ,
\end{equation}
and their Lemma~14 is $\PH(m_{p/q}^{\infty})=c_{m_{p/q}}/(2^{q}-3^{p})$, our
Proposition~\ref{prop:shadow}. From their Definition~16, $g(p/q)=\tfrac13\,2^{q-1}/(3^{p}-2^{q})$,
and their (9)--(10), the approximants $R_k:=-P_k/Q_k$ to $\PH(1c_\gamma)$ are
\[
  P_k=3\varphi(v_k)-2^{q_k-1},\quad Q_k=3(3^{p_k}-2^{q_k})\ \ (k\text{ even}),\qquad
  P_k=\varphi(v_k),\quad Q_k=3^{p_k}-2^{q_k}\ \ (k\text{ odd}),
\]
with $v_k=m_{p_k/q_k}$, and $R_k\to\PH(1c_\gamma)$ in $\Zt$ by their Lemma~17.

Two points of scope. First, all of this is \S3 of \cite{LS09} and is purely $2$-adic. Section~4 of
the same paper leaves $\Zt$ for the real-valued $\PH_{\R}$ and opens by observing that ``using the
absolute value as the norm, the proof of Lemma~12 fails''; its devil's-staircase results are a
separate development, and \S5 there records that below $\log2/\log3$ even their Lemmas 12, 14, 24
and 25 fail in $\R$. Nothing below uses any real-to-$2$-adic transfer, and in particular nothing
uses \cite[Theorem 1]{LS21}. Second, \cite{LS09} contains no indexing error: the $j=0$ convention
belongs to $0c_\alpha$ and $1c_\alpha$, which is exactly what their notation says.

\begin{proposition}[L\'opez--Stoll's determinant; the coprimality is a corollary]\label{prop:LSdet}
For every $k\ge0$,
\[
  P_{k+1}Q_k-P_kQ_{k+1}=(-1)^{k+1}\,2^{\,q_{k+1}+q_k-1},
\]
and consequently $\gcd(P_k,Q_k)=1$ for every $k$, so $H(R_k)=\max(|P_k|,|Q_k|)$ exactly.
\end{proposition}

\begin{proof}
The determinant is \cite[Lemma 19]{LS09}, whose induction is there omitted; it telescopes. Writing
$D_k:=P_{k+1}Q_k-P_kQ_{k+1}$, the recursion \cite[(12)]{LS09}
$P_{k+1}=B_{k+1}P_k+A_{k+1}P_{k-1}$ and likewise for $Q$, with $A_{k+1}=2^{q_{k+1}-q_{k-1}}$, gives
$D_k=-A_{k+1}D_{k-1}$, and $D_0=P_1Q_0-P_0Q_1=-2^{q_1}$. Hence $D_k=(-1)^{k+1}2^{E_k}$ with
\[
  E_k=q_1+\sum_{j=1}^{k}\bigl(q_{j+1}-q_{j-1}\bigr)=q_1+(q_{k+1}+q_k)-(q_0+q_1)=q_k+q_{k+1}-1,
\]
the sum telescoping and $q_0=1$. For the coprimality, every $Q_k$ is odd, $3^{p_k}$ being odd and
$2^{q_k}$ even; and $\gcd(P_k,Q_k)$ divides $D_k=\pm2^{E_k}$ as well as the odd number $Q_k$, so it
is $1$. This corollary is not recorded in \cite{LS09}.
\end{proof}

\subsection{The corrected approximants}\label{ss:corrected}
Let $W_k$ be the length-$q_k$ prefix of the \emph{characteristic} word $c_\gamma$ (indices $j\ge1$)
and set
\[
  S_k:=\PH(W_k^{\infty})=\frac{c_{W_k}}{2^{q_k}-3^{p_k}} .
\]

\begin{proposition}\label{prop:Sk}
For every irrational $\gamma\in(0,1)$ and every sufficiently large $k$:
\begin{enumerate}
\item $k(W_k)=p_k$, and writing $M$ for the central word of $\Xqp$ at $(q,p)=(q_k,p_k)$,
\[
  W_k=\begin{cases}
    M10, & p_k/q_k<\gamma\ \ \text{(a lower convergent; $k$ even)},\\[2pt]
    M01, & p_k/q_k>\gamma\ \ \text{(an upper convergent; $k$ odd)};
  \end{cases}
\]
in either case $W_k$ is a cyclic rotation of $\Xqp$.
\item $S_k=\dfrac{3R_k+1}{2}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) From $|\gamma-p_k/q_k|<1/(q_kq_{k+1})$ we get $|j\gamma-jp_k/q_k|<1/q_k$ for $1\le j<q_k$,
while $jp_k/q_k$ is at distance at least $1/q_k$ from every integer for those $j$ since
$q_k\nmid jp_k$; hence $\lfloor j\gamma\rfloor=\lfloor jp_k/q_k\rfloor$ for $1\le j\le q_k-1$,
which identifies the letters of $c_\gamma$ with those of $\Xqp$ for $1\le j\le q_k-2$, i.e.\
identifies $M$. The last two letters are settled by $|q_k\gamma-p_k|<\min(\gamma,1-\gamma)$, which
holds for all large $k$, and give $M10$ below and $M01$ above. Both are rotations of $\Xqp=0M1$:
the first is its one-place rotation, the second is the one-place rotation of the upper Christoffel
word $v_k=1M0$, which shares the central word $M$. Finally $p_k/q_k<\gamma$ exactly for even $k$.

(2) This must be proved case by case. It is \emph{not} enough to say that $W_k$ and $v_k$ are the
length-$q_k$ prefixes of $c_\gamma$ and $1c_\gamma$: by (1), the length-$q_k$ prefix of
$1c_\gamma$ is $1M0=v_k$ at an upper convergent but $1M1\ne v_k$ at a lower one. Write
$\Delta=2^{q_k}-3^{p_k}$ and $C=c_M$. Reading
$c_w=\sum_{i:w_i=1}2^{i}3^{\#\{i'>i\,:\,w_{i'}=1\}}$ off directly, and using $k(M)=p_k-1$,
\[
  c_{v_k}=c_{1M0}=3^{\,p_k-1}+2C,\qquad
  c_{M01}=3C+2^{\,q_k-1},\qquad
  c_{M10}=3C+2^{\,q_k-2}.
\]
(In $1M0$ the leading $1$ has $p_k-1$ ones after it and every one of $M$ is shifted one place up.
In $M01$ every one of $M$ gains the final $1$ to its suffix count, and that $1$ contributes
$2^{q_k-1}$. In $M10$ every one of $M$ gains the $1$ at position $q_k-2$, which itself contributes
$2^{q_k-2}$.) At an \emph{upper} convergent $k$ is odd and the odd branch of (10) recalled in
\S\ref{ss:LSdet} gives $R_k=c_{v_k}/\Delta$, so
\[
  \frac{3R_k+1}{2}=\frac{3c_{v_k}+\Delta}{2\Delta}
   =\frac{3^{p_k}+6C+2^{q_k}-3^{p_k}}{2\Delta}
   =\frac{3C+2^{\,q_k-1}}{\Delta}=\frac{c_{M01}}{\Delta}=\frac{c_{W_k}}{\Delta}=S_k .
\]
At a \emph{lower} convergent $k$ is even and the even branch gives
$R_k=\bigl(3c_{v_k}-2^{\,q_k-1}\bigr)/(3\Delta)$, so
\[
  \frac{3R_k+1}{2}=\frac{3c_{v_k}-2^{\,q_k-1}+\Delta}{2\Delta}
   =\frac{3^{p_k}+6C-2^{\,q_k-1}+2^{q_k}-3^{p_k}}{2\Delta}
   =\frac{3C+2^{\,q_k-2}}{\Delta}=\frac{c_{M10}}{\Delta}=S_k .\qedhere
\]
\end{proof}

The coprimality that the exponent argument needs now follows from
Proposition~\ref{prop:LSdet} alone, with no word-theoretic input at all.

\begin{proposition}[The signed adjacent determinant, and coprimality]\label{prop:signdet}
Put $\Delta_k:=2^{q_k}-3^{p_k}$, so that $S_k=c_{W_k}/\Delta_k$ by Proposition~\ref{prop:Sk}.
Then for all large $k$
\begin{equation}\label{eq:signdet}
  c_{W_{k+1}}\Delta_k-c_{W_k}\Delta_{k+1}=(-1)^{k}\,2^{\,q_k+q_{k+1}-2},
\end{equation}
and consequently $\gcd\bigl(c_{W_k},\Delta_k\bigr)=1$: the fraction $c_{W_k}/\Delta_k$ is already
in lowest terms, with reduced denominator $|\Delta_k|$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:Sk}(2), $S_{k+1}-S_k=\tfrac32(R_{k+1}-R_k)$, and by
Proposition~\ref{prop:LSdet}, $R_{k+1}-R_k=-(-1)^{k+1}2^{\,q_k+q_{k+1}-1}/(Q_kQ_{k+1})$. Exactly
one of $k,k+1$ is even, so
$Q_kQ_{k+1}=3(3^{p_k}-2^{q_k})(3^{p_{k+1}}-2^{q_{k+1}})=3\Delta_k\Delta_{k+1}$, and the factor $3$
cancels against the $\tfrac32$:
\[
  S_{k+1}-S_k=\frac{(-1)^{k}\,2^{\,q_k+q_{k+1}-2}}{\Delta_k\Delta_{k+1}} .
\]
On the other hand $S_{k+1}-S_k=(c_{W_{k+1}}\Delta_k-c_{W_k}\Delta_{k+1})/(\Delta_k\Delta_{k+1})$,
which is \eqref{eq:signdet}. No coprimality was used in deriving it. Now let $d$ be a common
divisor of $c_{W_k}$ and $\Delta_k$. By \eqref{eq:signdet}, $d$ divides
$2^{\,q_k+q_{k+1}-2}$; but $d$ also divides the odd number $\Delta_k$, so $d=1$.
\end{proof}

\begin{corollary}[The shadow-height law]\label{cor:height}
For every irrational $\gamma\in(0,1)$ and all large $k$, the reduced denominator of $S_k$ is
exactly $|\Delta_k|=|2^{q_k}-3^{p_k}|$, and
\begin{equation}\label{eq:heightlaw}
  h_k:=\log_2 H(S_k)=\Av\,q_k+O(\log q_k).
\end{equation}
\end{corollary}

\begin{proof}
The reduced denominator is Proposition~\ref{prop:signdet}, so
$H(S_k)=\max\bigl(c_{W_k},|\Delta_k|\bigr)$. The upper bound in \eqref{eq:heightlaw} is
\eqref{eq:hbound}. For the lower bound, $|p_k-\gamma q_k|<1/q_{k+1}$ gives
$p_k\log_2 3=\Av q_k+o(1)$ when $\Av>1$, so
$|\Delta_k|=3^{p_k}\bigl|1-2^{\,q_k-p_k\log_2 3}\bigr|$ with exponent
$-(\Av-1)q_k+o(1)\to-\infty$, whence $\log_2|\Delta_k|=\Av q_k+o(1)$; for $\gamma<\beta$ the same
computation with the roles exchanged gives $q_k+o(1)=\Av q_k+o(1)$. At $\gamma=\beta$ exactly the
two terms are comparable and a wall-based argument would need a lower bound on the linear form
$q_k-p_k\log_2 3$, i.e.\ a quantitative result on linear forms in logarithms. That is avoided by
bounding the \emph{numerator} instead: $\beta>\tfrac12$, so consecutive ones of $c_\beta$ sit at
distance $1$ or $2$ and $c_\beta$ has no factor $00$; by Proposition~\ref{prop:Sk}(1) exactly one
of the last two letters of $W_k$ is a $1$, and $c_{W_k}$ being a sum of positive terms one of which
is that letter's, $c_{W_k}\ge2^{\,q_k-2}$. With the gcd equal to $1$ this gives
$h_k\ge q_k-2=\Av q_k-2$, since $\Av=1$ at the critical slope. So \eqref{eq:heightlaw} holds at
every slope, with no hypothesis on the partial quotients.
\end{proof}

\begin{proposition}[The depth law]\label{prop:depth2}
For every irrational $\gamma\in(0,1)$ and all large $k$,
\[
  \vtwo\bigl(S_{k+1}-S_k\bigr)=\vtwo\bigl(\PH(c_\gamma)-S_k\bigr)=q_k+q_{k+1}-2 .
\]
Writing $S_k=N_k/D_k$ in lowest terms, one has
\[
  D_k=|\Delta_k|,\qquad N_k=\operatorname{sgn}(\Delta_k)\,c_{W_k},\qquad
  N_{k+1}D_k-N_kD_{k+1}=\pm\,2^{\,q_k+q_{k+1}-2},
\]
an equality and not merely a divisibility.
\end{proposition}

\begin{proof}
The displayed formula for $S_{k+1}-S_k$ in the proof of Proposition~\ref{prop:signdet} has odd
denominator, so $\vtwo(S_{k+1}-S_k)=q_k+q_{k+1}-2$; and since $q_k+q_{k+1}$ is strictly
increasing, the later differences have strictly larger valuation, so
$\vtwo(\PH(c_\gamma)-S_k)$ equals the same value. The reduced form is
Proposition~\ref{prop:signdet}, and the determinant is \eqref{eq:signdet} after transporting the
sign of $\Delta_k$ into the numerator.
\end{proof}

\begin{remark}[The sign is not a formality]\label{rem:sign}
Since $c_{W_k}>0$ always, the numerator $N_k$ of the reduced fraction is $-c_{W_k}$ exactly when
$\Delta_k<0$, and that is governed by $p_k/q_k$ against $\beta$, not against $\gamma$:
\[
  \Delta_k=2^{q_k}-3^{p_k}>0 \iff q_k>p_k\log_2 3 \iff \frac{p_k}{q_k}<\beta .
\]
Hence for $\gamma<\beta$ the sign is eventually $+$, for $\gamma>\beta$ eventually $-$, and
\emph{at $\gamma=\beta$ it alternates for ever}, the convergents falling alternately below and above
$\beta$. So $N_k=-c_{W_k}$ infinitely often precisely when $\gamma\ge\beta$; at the resonance slope
it happens at every other level. Dropping the sign does not merely misplace it: it changes the
rational number and destroys the determinant. At $\gamma=\beta$,
\begin{center}
\begin{tabular}{ccrrr}
\toprule
$k$ & $W_k$ & $c_{W_k}$ & $\Delta_k$ & $S_k$\\
\midrule
$2$ & $10$       & $1$   & $1$  & $1$\\
$3$ & $101$      & $7$   & $-1$ & $-7$\\
$4$ & $10110110$ & $421$ & $13$ & $421/13$\\
\bottomrule
\end{tabular}
\end{center}
With the signed numerators, $N_3D_2-N_2D_3=-7-1=-8=\pm2^{2+3-2}$ and
$N_4D_3-N_3D_4=421+91=512=2^{3+8-2}$, as Proposition~\ref{prop:depth2} requires. Taking the
numerators unsigned would give $7-1=6$ and $421-91=330$, neither a power of $2$. Away from
resonance the sign is eventually constant and the unsigned form is eventually harmless; the
statement of Proposition~\ref{prop:depth2} is uniform, so it carries the sign.
\end{remark}

\subsection{Christoffel periods have coprime shadows}\label{ss:coprime}
Proposition~\ref{prop:signdet} already supplies all the coprimality the exponent argument needs,
and it does so from the inherited determinant alone. In fact the \emph{general} statement does too,
by a short reduction we record first, so that nothing below is claimed to be inaccessible from the
2009 identities.

\begin{proposition}[The general statement, from the determinant]\label{prop:oddindex}
Let $0<p<q$ with $\gcd(p,q)=1$. Then $\gcd\bigl(c_w,2^{q}-3^{p}\bigr)=1$ for every cyclic rotation
$w$ of $\Xqp$.
\end{proposition}

\begin{proof}
Every rational has exactly two continued-fraction representations, of consecutive lengths; choose
the one of \emph{odd} length, $p/q=[0;a_1,\dots,a_k]$ with $k$ odd, and extend it to an irrational
$\gamma=[0;a_1,\dots,a_k,a_{k+1},\dots]$ with $a_{k+1}$ large enough that
$|q_k\gamma-p_k|<\min(\gamma,1-\gamma)$. Then $p_k/q_k=p/q$ with $k$ odd, so $p_k/q_k>\gamma$ and
Proposition~\ref{prop:Sk}(1) gives $W_k=M01$, a rotation of $\Xqp$; and
Proposition~\ref{prop:signdet} gives $\gcd(c_{W_k},\Delta_k)=1$, i.e.\ the claim for that one
rotation. Lemma~\ref{lem:rotinv} below --- equation \eqref{eq:rot21}, which needs no Christoffel
theory --- then transports it to every rotation.
\end{proof}

So the theorem of this subsection is not a new input. What the remainder of the subsection adds is a
\emph{uniform} formulation and an alternative \emph{elementary} proof: one that works directly from
the Farey factorisation of $\Xqp$, with no continued fraction, no choice of ambient slope and no
appeal to the 2009 determinant. It is Theorem 7.6 of \cite{DJexp}, and we give it in full because
the uniform form is what makes the statement one about Christoffel words rather than about slopes.
The ingredients split sharply. The concatenation identity \eqref{eq:concat} is \cite{HH97}, via
\cite[(8)]{LS09}. The adjacent-swap combinatorics is classical floor calculus on Christoffel words
and their Farey parents \cite{Reutenauer19}. What is new is the pairing of the two: the
\emph{commutator} of the two orderings of the Farey factorisation is $\{2,3\}$-smooth, while the
wall is a unit at $2$ and at $3$.

For coprime $0<p<q$ let $\Xqp$ be the lower Christoffel word $w_i=\lfloor(i+1)p/q\rfloor-\lfloor
ip/q\rfloor$ ($0\le i<q$), and let $(q_-,p_-)$, $(q_+,p_+)$ be its Farey parents:
$pq_--qp_-=1$, $p_+q-pq_+=1$, $q_-+q_+=q$, $p_-+p_+=p$, with $U=X(q_-,p_-)$, $V=X(q_+,p_+)$ and
$\Xqp=UV$.

\begin{lemma}[The adjacent swap; classical]\label{lem:swap}
The cyclic rotation of $\Xqp$ by $q_-$ letters is exactly $VU$, and $\Xqp$ and $VU$ differ in
exactly two adjacent positions, $q_+-1$ and $q_+$, where $\Xqp$ reads $01$ and $VU$ reads $10$.
Moreover $\lfloor(q_+-1)p/q\rfloor=p_+-1$, so the suffix after those two positions carries exactly
$p_-$ ones.
\end{lemma}

\begin{proof}
Write $S_j(w)=w_0+\dots+w_{j-1}$. Since $pq_-=qp_-+1$ we have $S_{q_-}(\Xqp)=\lfloor
q_-p/q\rfloor=p_-$, so $S_j(VU)=\lfloor(j+q_-)p/q\rfloor-p_-=\lfloor(jp+1)/q\rfloor$, against
$S_j(\Xqp)=\lfloor jp/q\rfloor$. These differ, by exactly $1$, precisely when $q\mid jp+1$, i.e.\
when $j\equiv-p^{-1}\equiv-q_-\equiv q_+\pmod q$; for $1\le j<q$ that is the single index
$j=q_+$. Letters being the differences $S_{j+1}-S_j$, the two words differ exactly at $q_+-1$,
where $VU$ has the larger letter, and at $q_+$, where it has the smaller, which over $\{0,1\}$
forces $01$ against $10$. Finally $p_+q-pq_+=1$ gives $q_+p/q=p_+-1/q$, so
$(q_+-1)p/q=p_+-(1+p)/q$ with $0<(1+p)/q\le1$ and the floor is $p_+-1$; the swapped pair contains
one $1$, so the suffix carries $p-(p_+-1)-1=p_-$ ones.
\end{proof}

\begin{lemma}[Rotation invariance of the gcd]\label{lem:rotinv}
Let $w$ be a binary word of length $q$ with $k\ge1$ ones and let $w=AB$ be any factorisation. Then
\begin{equation}\label{eq:rot21}
  2^{\,\ell(A)}c_{BA}-3^{\,k(A)}c_{AB}=\bigl(2^{q}-3^{k}\bigr)c_A .
\end{equation}
Consequently $\gcd\bigl(c_{w'},|2^{q}-3^{k}|\bigr)$ takes the same value for every cyclic rotation
$w'$ of $w$.
\end{lemma}

\begin{proof}
Apply \eqref{eq:concat} twice: $c_{AB}=3^{k(B)}c_A+2^{\ell(A)}c_B$ and
$c_{BA}=3^{k(A)}c_B+2^{\ell(B)}c_A$. Then
\[
  2^{\ell(A)}c_{BA}-3^{k(A)}c_{AB}
  =2^{\ell(A)}3^{k(A)}c_B+2^{\ell(A)+\ell(B)}c_A-3^{k(A)+k(B)}c_A-3^{k(A)}2^{\ell(A)}c_B,
\]
and the two $c_B$ terms cancel identically, leaving \eqref{eq:rot21}. For $k\ge1$ the wall
$2^{q}-3^{k}$ is odd, $3^{k}$ being odd, and prime to $3$, being $\equiv2^{q}\not\equiv0$; so
$2^{\ell(A)}$ and $3^{k(A)}$ are units modulo any divisor of it, and \eqref{eq:rot21} shows that a
divisor of the wall divides $c_{AB}$ if and only if it divides $c_{BA}$. Every rotation of $w$ is
$BA$ for some factorisation $w=AB$, so one application suffices. (At $k=0$ the wall is $2^{q}-1$,
which $3$ divides when $q$ is even; but then $w=0^{q}$ has $c_w=0$ and every rotation has
gcd $|2^{q}-1|$, so the conclusion holds trivially. Theorem~\ref{thm:coprime} uses the lemma only
with $k=p\ge1$.)
\end{proof}

\begin{lemma}[The carry commutator]\label{lem:comm}
With $U,V$ the Farey parents of $\Xqp$, $\ c_{UV}-c_{VU}=2^{\,q_+-1}3^{\,p_-}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:swap}, $UV=P01R$ and $VU=P10R$ with $\ell(P)=q_+-1$ and $k(R)=p_-$. In $c_w$ the
contribution of a letter depends only on its position and on the number of ones strictly after it.
The ones of $R$ occupy the same positions with the same suffix counts in both words. Each one of
$P$ has the same suffix count in both as well, the swapped pair containing exactly one $1$ either
way. The swapped pair itself contributes $2^{q_+}3^{p_-}$ to $c_{UV}$ and $2^{q_+-1}3^{p_-}$ to
$c_{VU}$. Subtracting gives the claim; the degenerate case $q_+=1$, where $P$ is empty, is
included.
\end{proof}

\begin{theorem}[Christoffel periods have coprime shadows; {\cite[Thm.~7.6]{DJexp}}]\label{thm:coprime}
Let $0<p<q$ with $\gcd(p,q)=1$. Then for every cyclic rotation $w$ of $\Xqp$,
\[
  \gcd\bigl(c_w,\,2^{q}-3^{p}\bigr)=1,
\]
that is, the periodic shadow $\PH(w^{\infty})=c_w/(2^{q}-3^{p})$ is already in lowest terms.
\end{theorem}

\begin{proof}
Let $d=\gcd\bigl(c_{\Xqp},|2^{q}-3^{p}|\bigr)$. By Lemma~\ref{lem:rotinv} this is also the gcd for
every rotation, in particular for $VU$, so $d$ divides both $c_{UV}$ and $c_{VU}$ and hence their
difference, which by Lemma~\ref{lem:comm} is $2^{q_+-1}3^{p_-}$. But $d$ divides $2^{q}-3^{p}$,
which is odd and not divisible by $3$; so $\gcd(d,6)=1$, and a divisor of $2^{q_+-1}3^{p_-}$ prime
to $6$ is $1$.
\end{proof}

The hypothesis cannot be dropped: the theorem is about a \emph{single} Christoffel period and its
rotations. For \emph{products} of Christoffel blocks the gcd can grow exponentially
(\cite[Prop.~6.1]{DJexp}), and Theorem~\ref{thm:coprime} says nothing about them.

Nothing downstream depends on which of the three routes is taken. For the exponent results we use
Proposition~\ref{prop:signdet}; Proposition~\ref{prop:oddindex} shows the general statement follows
from the same source; Theorem~\ref{thm:coprime} gives it uniformly and elementarily, and is
recorded for that.

So the corrected determinant is exactly one power of two smaller than \cite[Lemma 19]{LS09}, and
the single lost power of $2$ is the passage $x\mapsto(3x+1)/2$ from $1c_\gamma$ to $c_\gamma$. Note
also that Proposition~\ref{prop:depth2} re-proves the depth $q_k+q_{k+1}-2$ as a $2$-adic valuation
rather than as a longest common prefix, independently of \cite[\S4.2]{BHZ06}.

\subsection{Two measure lemmas}\label{sec:measure}
The dichotomy below uses the joint-limsup measure lemma of Bugeaud--Pejkovi\'c. We first record an
elementary separation estimate and an elementary measure lemma of our own, which are weaker but
self-contained, and which suffice at $\Av=1$ (Corollary~\ref{thm:Bstar}).

\begin{lemma}[Lower bound for shadow heights]\label{lem:hlow}
Let $R\ne R'$ be rationals with odd denominators. Then
$\vtwo(R-R')\le\log_2 H(R)+\log_2 H(R')+1$.
\end{lemma}

\begin{proof}
Write $R=A/B$, $R'=A'/B'$ in lowest terms with $B,B'$ odd. Then $R-R'=(AB'-A'B)/(BB')$ with
$BB'$ odd, so $\vtwo(R-R')=\vtwo(AB'-A'B)$, and $AB'-A'B$ is a nonzero integer of absolute value at
most $|A|B'+|A'|B\le2H(R)H(R')$.
\end{proof}

\begin{lemma}[Abstract measure lemma]\label{lem:P}
Let $\xi\in\Zt$ be irrational and let $(R_k)_{k\ge1}$ be pairwise distinct rationals with odd
denominators, $L_k:=\vtwo(\xi-R_k)<\infty$ and $h_k:=\log_2 H(R_k)\to\infty$ strictly increasing.
Put
\[
  \theta:=\liminf_k\frac{L_k}{h_k},\qquad \Theta:=\limsup_k\frac{L_k}{h_k},\qquad
  g:=\limsup_k\frac{h_{k+1}}{h_k}.
\]
Assume $\Theta<\infty$, $g<\infty$ and $\theta>1$. Then for every
$\mu>\max\bigl(\Theta,\,1+g/(\theta-1)\bigr)$ there is $C>0$ with
$|\xi-r|_2\ge C\,H(r)^{-\mu}$ for all $r\in\Q\cap\Zt$.
\end{lemma}

\begin{proof}
\emph{Basic step.} Let $r=p/q$ in lowest terms with $q>0$ odd, $H=H(r)$, and suppose $r\ne R_k$,
$R_k=A_k/B_k$. By Lemma~\ref{lem:hlow} applied to $r$ and $R_k$,
$\vtwo(R_k-r)\le h_k+\log_2 H+1$. If moreover $L_k>h_k+\log_2 H+1$ then
$\vtwo(\xi-R_k)=L_k>\vtwo(R_k-r)$, so the two valuations differ and the ultrametric equality gives
$\vtwo(\xi-r)=\vtwo(R_k-r)\le h_k+\log_2 H+1$, whence
\begin{equation}\label{eq:basic}
  |\xi-r|_2\ \ge\ 2^{-1}\,2^{-h_k}H^{-1}.
\end{equation}

\emph{Measure.} Fix $\mu$ as stated and choose $\epsilon>0$ with
$\mu>\max\bigl(\Theta+\epsilon,\,1+(g+\epsilon)/(\theta-1-\epsilon)\bigr)$, then $N$ with
$\theta-\epsilon<L_k/h_k<\Theta+\epsilon$ and $h_{k+1}/h_k<g+\epsilon$ for all $k\ge N$.

If $r=R_k$ for some $k\ge N$ then $H=2^{h_k}>1$ and
$|\xi-r|_2=2^{-L_k}=H^{-L_k/h_k}\ge H^{-(\Theta+\epsilon)}\ge H^{-\mu}$. The finitely many $k<N$
have bounded height and are absorbed into $C$.

Otherwise $r\ne R_k$ for all $k$. Put $X=\log_2 H$ and let $k$ be the largest index with
$h_k\le(\mu-1)X-1$; for $X$ large this $k$ exists and $k\ge N$. Then $h_{k+1}>(\mu-1)X-1$, so
$h_k>h_{k+1}/(g+\epsilon)>\bigl((\mu-1)X-1\bigr)/(g+\epsilon)$. Now
$L_k>(\theta-\epsilon)h_k$, and $L_k>h_k+X+1$ holds as soon as
$h_k(\theta-1-\epsilon)>X+1$, for which it suffices that
$(\theta-1-\epsilon)\bigl((\mu-1)X-1\bigr)>(g+\epsilon)(X+1)$; as $X\to\infty$ this is implied by
$(\theta-1-\epsilon)(\mu-1)>g+\epsilon$, i.e.\ by the choice of $\epsilon$. So the basic step
applies, and \eqref{eq:basic} together with $h_k\le(\mu-1)X-1$ gives
$|\xi-r|_2\ge2^{-1-h_k-X}\ge2^{-\mu X}=H^{-\mu}$. The finitely many $r$ with $X$ below the
resulting threshold have bounded height and are absorbed into $C$.
\end{proof}

The hypothesis $\Theta<\infty$ is not a convenience: $\Theta=\infty$ says exactly that $\xi$ is a
$2$-adic Liouville number, i.e.\ that the conclusion is false. Lemma~\ref{lem:P} therefore fails
precisely where it must.

\subsection{The bounded-type dichotomy}\label{ss:dichotomy}

\begin{theorem}[Bounded-type dichotomy at every slope]\label{thm:dichotomy}
For every irrational $\gamma\in(0,1)$,
\[
  \mut\bigl(\PH(c_\gamma)\bigr)<\infty
  \iff \text{the partial quotients of }\gamma\text{ are bounded},
\]
and in the bounded case
\begin{equation}\label{eq:twosided}
  \frac{1+\Lambda}{\Av}\ \le\ \mut\bigl(\PH(c_\gamma)\bigr)\ \le\
  \max\Bigl\{\frac{1+\Lambda}{\Av},\ 1+\frac{\Av\,\lambda}{1+\lambda-\Av}\Bigr\}.
\end{equation}
The same holds for $\PH(1c_\gamma)$, $\PH(0c_\gamma)$ and every shift, the affine maps
\eqref{eq:affine} changing $H$ by a bounded factor.
\end{theorem}

\begin{proof}
If the partial quotients are unbounded then $\Lambda=\infty$ and $\mut=\infty$ by
Theorem~\ref{thm:liouville}. Assume them bounded, so $\Lambda<\infty$; the lower bound in
\eqref{eq:twosided} is Theorem~\ref{thm:quant} with $\mut=1+\om$ and
$\ice(c_\gamma)=1+\Lambda$. For the upper bound apply the measure lemma \cite[Lem.~2]{BP18} to the
approximants $S_k$ with $\vartheta_k:=L_k/h_k$. Its hypotheses hold: $\PH(c_\gamma)\in\Zt$ and each
$S_k\in\Q\cap\Zt$, the wall being odd; the $S_k$ are in lowest terms with reduced denominator
$|\Delta_k|$ by Corollary~\ref{cor:height}; the $S_k$ are pairwise distinct for large $k$, because
by Proposition~\ref{prop:depth2} the valuations $\vtwo(\PH(c_\gamma)-S_k)=q_k+q_{k+1}-2$ are
strictly increasing, so no two can coincide (we do \emph{not} need the reduced denominators to be
monotone, and at $\gamma=\beta$ they need not be: $|\Delta_2|=|\Delta_3|=1$ there);
$h_k\to\infty$ by \eqref{eq:heightlaw}; the relation $|\PH(c_\gamma)-S_k|_2=2^{-L_k}=H(S_k)^{-\vartheta_k}$ is an
identity by the choice of $\vartheta_k$, with $L_k=q_k+q_{k+1}-2$ from
Proposition~\ref{prop:depth2}; and $\vartheta_k\to(1+\lambda)/\Av$ along the relevant
subsequences, which exceeds $1$ since $\Av<\log_2 3<2\le1+\lambda$. The lemma's threshold is
$\max\bigl(\limsup\vartheta_k,\,1+\limsup_k h_{k+1}/(L_k-h_k)\bigr)$. By
Corollary~\ref{cor:height} and Proposition~\ref{prop:depth2},
\[
  \frac{h_{k+1}}{L_k-h_k}
  =\frac{\Av q_{k+1}+O(\log q_{k+1})}{q_k+q_{k+1}-2-\Av q_k-O(\log q_k)}
  =F\!\left(\frac{q_{k+1}}{q_k}\right)+o(1),
\]
and $F'(t)$ has the sign of $\Av(1-\Av)$, so for $\Av>1$ the function $F$ decreases and the limit
superior is attained at $t=\lambda$, giving $F(\lambda)$; at $\Av=1$ one has $F\equiv1$ and the
threshold is $\max(1+\Lambda,2)=1+\Lambda$ because $\Lambda\ge\varphi$
(Proposition~\ref{prop:icefloor}). Also $\limsup\vartheta_k=(1+\Lambda)/\Av=\Theta$. This is
\eqref{eq:twosided}.

Finally the right-hand side of \eqref{eq:twosided} is finite. The only way $1+F(\lambda)$ could
blow up is $1+\lambda-\Av\to0$, and that cannot happen: $q_{k+1}/q_k=a_{k+1}+q_{k-1}/q_k>1$ gives
$\lambda\ge1$, while $\Av\le\log_2 3$, so
\[
  1+\lambda-\Av\ \ge\ 2-\log_2 3\ =\ 0.415037\ldots\ >\ 0
\]
at every irrational slope. Hence $\Lambda<\infty$ forces $\mut<\infty$; and conversely
$\Lambda<\infty$ is equivalent to boundedness of $(a_k)$, again because
$q_{k+1}/q_k=a_{k+1}+q_{k-1}/q_k$.
\end{proof}

\begin{corollary}[Exact exponents, including above the resonance]\label{cor:exact}
If $\gamma$ is of bounded type and
\begin{equation}\label{eq:region}
  1+\frac{\Av\,\lambda}{1+\lambda-\Av}\ \le\ \frac{1+\Lambda}{\Av},
\end{equation}
then $\mut(\PH(c_\gamma))=(1+\Lambda)/\Av=\ice(c_\gamma)/\Av$ exactly. In particular \eqref{eq:region}
holds whenever $\Av=1$, i.e.\ for every bounded-type $\gamma\le\beta$, recovering
$\mut=1+\Lambda$; and it holds at the four slopes
\[
  \mut=3.046398335953854\ldots\ (\gamma=1/\sqrt2),\qquad
  \mut=3.216527967717657\ldots\ (\gamma=\sqrt3-1),
\]
\[
  \mut=3.820311496675064\ldots\ (\gamma=[0;\overline{1,3}]),\qquad
  \mut=5.063162286709175\ldots\ (\gamma=[0;\overline{1,5}]),
\]
all four above the resonance slope $\beta$.
\end{corollary}

\begin{proof}
Immediate from \eqref{eq:twosided}: \eqref{eq:region} says that the second term of the maximum does
not exceed the first. At $\Av=1$, $F\equiv1$ and the left side of \eqref{eq:region} is $2\le
1+\Lambda$ since $\Lambda\ge\varphi$. The four values are $\Theta$ computed from the purely periodic
continued fractions; see Appendix~\ref{app:verif}.
\end{proof}

\begin{lemma}[The gap at non-noble slopes]\label{lem:nonnoble}
Call $\gamma$ \emph{noble} if its partial quotients are eventually all $1$. If $\gamma$ is not
noble then $\Lambda\ge1+\sqrt2$, and hence $\ice(c_\gamma)=1+\Lambda\ge2+\sqrt2=3.4142135\ldots$.
\end{lemma}

\begin{proof}
Write $r_k=q_{k+1}/q_k=a_{k+1}+1/r_{k-1}$. If $\Lambda=\infty$ there is nothing to prove, so let
$\Lambda<\infty$ and fix $\varepsilon>0$; then $r_{k-1}<\Lambda+\varepsilon$ for all large $k$. By
hypothesis $a_{k+1}\ge2$ for infinitely many $k$, and along those indices
$r_k\ge2+1/r_{k-1}>2+1/(\Lambda+\varepsilon)$ eventually. Taking the limit superior over those
indices, $\Lambda\ge2+1/(\Lambda+\varepsilon)$ for every $\varepsilon>0$, so
$\Lambda\ge2+1/\Lambda$, i.e.\ $\Lambda^{2}-2\Lambda-1\ge0$, i.e.\ $\Lambda\ge1+\sqrt2$. The value
of $\ice$ is Proposition~\ref{prop:icefla}.
\end{proof}

\begin{corollary}[Transcendence at every non-noble slope]\label{cor:nonnoble}
Let $\gamma\in(0,1)$ be irrational and not noble. Then \eqref{eq:T} holds --- with no hypothesis
on the size of $\gamma$ --- so $\PH(c_\gamma)$, $\PH(1c_\gamma)$, $\PH(0c_\gamma)$ and $\PH$ of
every shift of these words are transcendental, and
\[
  \mut\bigl(\PH(c_\gamma)\bigr)\ \ge\ \frac{2+\sqrt2}{\log_2 3}\ =\ 2.1541289\ldots\ >\ 2 .
\]
Consequently the only slopes left outside the reach of the single-place argument of
\S\ref{sec:main} are the noble ones with $\gamma\ge\gs$, a countable set.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:nonnoble}, $\ice(c_\gamma)\ge2+\sqrt2=3.4142135\ldots$, while
$2\Av\le2\log_2 3=3.1699250\ldots$; hence $\ice(c_\gamma)>2\Av$, which is \eqref{eq:T}, and
Theorem~\ref{thm:main} applies. The exponent bound is Theorem~\ref{thm:quant} in the form
$\mut\ge\ice(c_\gamma)/\Av$, together with $\Av\le\log_2 3$. If $\gamma$ \emph{is} noble then
$\Lambda=\varphi$ and $\ice=1+\varphi=\varphi^{2}$, so \eqref{eq:T} reads
$\varphi^{2}>2\gamma\log_2 3$, i.e.\ $\gamma<\gs$; and the noble slopes are countable, each being
determined by the finite tuple of partial quotients preceding its tail of $1$'s.
\end{proof}

This sharpens Corollary~\ref{cor:uncond} considerably, and it replaces the vaguer statement of
\S\ref{ss:aboveg} that slopes above $\gs$ ``with large partial quotients'' still satisfy
\eqref{eq:T}: the only possible failures are noble. It does \emph{not} settle the exponent there
--- see \S\ref{ss:region}, where a non-noble slope is exhibited at which \eqref{eq:region} fails.

\begin{corollary}[A sufficient condition for exactness]\label{cor:lambda7}
Let $\gamma$ be of bounded type with $\Lambda\ge7$ --- for instance, with $a_k\ge7$ for infinitely
many $k$. Then \eqref{eq:region} holds, so
\[
  \mut\bigl(\PH(c_\gamma)\bigr)=\frac{1+\Lambda}{\Av}=\frac{\ice(c_\gamma)}{\Av}.
\]
\end{corollary}

\begin{proof}
$F(t)=\Av t/(1+t-\Av)$ has $F'(t)$ of the sign of $\Av(1-\Av)$, so for $\Av\ge1$ it is
non-increasing; with $\lambda\ge1$ this gives $F(\lambda)\le F(1)=\Av/(2-\Av)$ and hence
\[
  1+F(\lambda)\ \le\ 1+\frac{\Av}{2-\Av}\ =\ \frac{2}{2-\Av}.
\]
So \eqref{eq:region} holds as soon as $2/(2-\Av)\le(1+\Lambda)/\Av$, i.e.\ as soon as
$\Lambda\ge2\Av/(2-\Av)-1$. That right-hand side is increasing in $\Av$, and
$\Av\le\log_2 3$, so it never exceeds
$2\log_2 3/(2-\log_2 3)-1=6.6376834\ldots<7$.
\end{proof}

\subsection{The case \texorpdfstring{$\Av=1$}{A=1}, by elementary means}\label{ss:Aone}
At $\Av=1$ the conclusion of Theorem~\ref{thm:dichotomy} can be had without the
Bugeaud--Pejkovi\'c lemma, from Lemma~\ref{lem:P} alone. This is how the result was first obtained,
and it is worth keeping, because Lemma~\ref{lem:P} is elementary and its hypotheses are visibly
checkable.

\begin{corollary}[The bounded-type measure at $\Av=1$]\label{thm:Bstar}
Let $\gamma\in(0,\beta]$ be irrational with bounded partial quotients, $\beta=\log_3 2$. Put
\[
  \lambda:=\liminf_k\frac{q_{k+1}}{q_k},\qquad \Lambda:=\limsup_k\frac{q_{k+1}}{q_k}
  \quad(\text{both finite, and }\lambda>1).
\]
Then for every $\mu>\max\bigl(1+\Lambda,\,1+\Lambda/\lambda\bigr)=1+\Lambda$ there is
$C>0$ with
\[
  \bigl|\PH(c_\gamma)-r\bigr|_2\ \ge\ C\,H(r)^{-\mu}\qquad\text{for all }r\in\Q\cap\Zt,
\]
and the same with $\PH(1c_\gamma)$ or $\PH(0c_\gamma)$ in place of $\PH(c_\gamma)$, after adjusting
$C$. For a constant partial quotient $a$, with $\lambda=\Lambda=(a+\sqrt{a^{2}+4})/2$, this reads
$\mu>1+\lambda$; e.g.\ $\mu>\varphi^{2}=2.6180\ldots$ for $\gamma=1/\varphi$ and
$\mu>2+\sqrt2=3.4142\ldots$ for $\gamma=\sqrt2-1$.
\end{corollary}

\begin{proof}
Let $W_k$ be the prefix of $c_\gamma$ of length $q_k$ and $R_k=\PH(W_k^{\infty})$; these are
pairwise distinct with odd denominators, as in Step~4. By Proposition~\ref{prop:icefla} and the
proof of \cite[\S4.2]{BHZ06}, $L_k:=\vtwo(\PH(c_\gamma)-R_k)=q_{k+1}+q_k-2$. Since
$\gamma\le\beta$ we have $\Av=1$, so \eqref{eq:hbound} gives the upper bound
$h_k<q_k+\log_2(3q_k)+\log_2 3$. For the lower bound, Lemma~\ref{lem:hlow} applied to $R_k\ne
R_{k+1}$ gives $L_k=\vtwo(R_k-R_{k+1})\le h_k+h_{k+1}+1$ (the valuation of the difference being
$\min(L_k,L_{k+1})=L_k$), whence
\[
  h_k\ \ge\ L_k-1-h_{k+1}\ >\ (q_{k+1}+q_k-3)-q_{k+1}-\log_2(3q_{k+1})-\log_2 3
  \ =\ q_k-O(\log q_{k+1}).
\]
Bounded partial quotients give $q_{k+1}\le(M+1)q_k$, so $\log q_{k+1}=O(\log q_k)$ and therefore
$h_k=q_k+O(\log q_k)$. Consequently
\[
  \theta=1+\lambda,\qquad \Theta=1+\Lambda,\qquad g=\Lambda,
\]
all finite, and $\theta>1$; indeed $q_{k+1}/q_k=a_{k+1}+q_{k-1}/q_k\ge1+1/(M+1)$, so
$\lambda>1$. Lemma~\ref{lem:P} applies with
$\max(\Theta,1+g/(\theta-1))=\max(1+\Lambda,1+\Lambda/\lambda)$. For a constant partial quotient
$\lambda=\Lambda>1$ and the maximum is $1+\lambda$. The statement for $\PH(1c_\gamma)$,
$\PH(0c_\gamma)$ follows from \eqref{eq:affine}, which changes $H(r)$ by a bounded factor.
\end{proof}

\subsection{What region \texorpdfstring{\eqref{eq:region}}{(the region)} is, and what remains open}
\label{ss:region}
The following is \textbf{T2}: $\lambda$ and $\Lambda$ are extremes of the eventually periodic orbit
of $q_{k+1}/q_k$, computed exactly from the continued fraction.

\begin{center}
\begin{tabular}{lrrrrrrl}
\toprule
slope & $\gamma$ & $\Av$ & $\lambda$ & $\Lambda$ & $\Theta$ & $1+F(\lambda)$ & \eqref{eq:region} \\
\midrule
$[0;\overline1]$ golden   & $0.618034$ & $1.00000$ & $1.61803$ & $1.61803$ & $2.61803$ & $2.00000$ & yes \\
$[0;\overline2]$          & $0.414214$ & $1.00000$ & $2.41421$ & $2.41421$ & $3.41421$ & $2.00000$ & yes \\
$[0;1,\overline2]$        & $0.707107$ & $1.12074$ & $2.41421$ & $2.41421$ & $3.04640$ & $2.17974$ & yes \\
$[0;\overline{1,2}]$      & $0.732051$ & $1.16027$ & $1.36603$ & $2.73205$ & $3.21653$ & $2.31450$ & yes \\
$[0;\overline{1,3}]$      & $0.791288$ & $1.25416$ & $1.26376$ & $3.79129$ & $3.82031$ & $2.56989$ & yes \\
$[0;\overline{1,5}]$      & $0.854102$ & $1.35372$ & $1.17082$ & $5.85410$ & $5.06316$ & $2.93974$ & yes \\
$[0;1,3,\overline1]$      & $0.783458$ & $1.24175$ & $1.61803$ & $1.61803$ & $2.10834$ & $2.45987$ & \textbf{no} \\
$[0;1,5,\overline1]$      & $0.848898$ & $1.34547$ & $1.61803$ & $1.61803$ & $1.94581$ & $2.71073$ & \textbf{no} \\
$[0;\overline{1,1,4}]$    & $0.549510$ & $1.00000$ & $1.21980$ & $4.54951$ & $5.54951$ & $2.00000$ & yes \\
$[0;\overline{1,4,2}]$    & $0.813275$ & $1.28901$ & $1.45182$ & $4.68879$ & $4.41330$ & $2.60939$ & yes \\
$[0;\overline{1,9}]$      & $0.908327$ & $1.43966$ & $1.10093$ & $9.90833$ & $7.57699$ & $3.39688$ & yes \\
\bottomrule
\end{tabular}
\end{center}

\noindent
The two rows of the table at which \eqref{eq:region} fails are golden-tail slopes, but
\eqref{eq:region} is \textbf{not} a condition on the tail of the continued fraction, and must not
be described as one. It fails at slopes that are not noble, and holds at slopes that are. For the
first, take
\[
  \gamma=[0;1,10,\overline2]=0.9123899343\ldots,\qquad \lambda=\Lambda=1+\sqrt2,
\]
whose continued fraction is eventually all $2$'s. Here $\Av=1.4461038\ldots$,
$\Theta=2.3609740\ldots$ and $1+F(\lambda)=2.7738866\ldots$, so \eqref{eq:region} fails. This can
be certified without the decimals: with $r=1+\sqrt2$, \eqref{eq:region} is equivalent to
\[
  (r-1)\Av^{2}+2(1+r)\Av-(1+r)^{2}\le0,
\]
whose left side is increasing in $\Av>0$ and equals $(209\sqrt2-240)/400>0$ already at
$\Av=27/20$, while $\Av>27/20$ for this slope. For the converse, the first row of the table ---
the golden slope itself, $\lambda=\Lambda=\varphi$ --- \emph{satisfies} \eqref{eq:region}. The
unresolved region is therefore defined by the inequality
\[
  1+\frac{\Av\lambda}{1+\lambda-\Av}\;>\;\frac{1+\Lambda}{\Av}
\]
and by nothing else.

Where \eqref{eq:region} fails, Theorem~\ref{thm:dichotomy} still supplies an upper bound; what is
missing is a \emph{matching} one. The conjectural value $\Theta$ cannot in general be the answer,
for a reason already visible in the table: a $2$-adic Dirichlet pigeonhole gives $\mut(\xi)\ge2$
for every irrational $\xi\in\Zt$ (\cite[Prop.~7.1]{DJexp}, proved there in full), whereas at
$\gamma=[0;1,5,\overline1]$ the table gives $\Theta=1.94581\ldots<2$. The crossing point is exactly
the constant of this paper:
\[
  \Theta=2 \text{ on an eventually-golden slope}
  \iff \frac{\varphi^{2}}{\gamma\log_2 3}=2
  \iff \gamma=\frac{1+\varphi}{2\log_2 3}=\gs=0.8258977\ldots
\]
So $\gs$, introduced in \S\ref{ss:main} as the threshold at which the \emph{transcendence} margin
$\ice-2\Av$ closes, is also the slope at which the conjectural exponent crosses the Dirichlet floor.
A formula of the shape $\max(2,\ice/\Av)$ is consistent with everything measured, but we have no
evidence for it and do not assert it. The one-sided inequality $\mut\ge\ice/\Av$ is unaffected.

\medskip
\noindent
\textbf{What remains open after Version~3.} The height obstruction of Version~2 is closed: the gcd is $1$ and \eqref{eq:heightlaw} holds at every slope. The dichotomy is settled at
every slope. The exponent is exact on \eqref{eq:region}. What is missing is a \emph{matching} upper
bound on $\mut$ in the region where $1+F(\lambda)>\Theta$; the natural repair is a denser family of
approximants with heights interleaving the $h_k$, which would shrink the numerator of the growth
term, and \cite[\S7.6]{DJexp} reports that the largest such family of periodized factors of
$c_\gamma$ does not suffice at $[0;1,3,\overline1]$. Note that this region is not the noble locus, and the two conditions govern different things.
What nobleness governs is the \emph{reach of the criterion used here}: by
Corollary~\ref{cor:nonnoble}, \eqref{eq:T} holds for every non-noble slope, and among noble slopes
it holds precisely when $\gamma<\gs$. Condition \eqref{eq:region} governs \emph{exactness} of the
exponent, and the slope $[0;1,10,\overline2]$ lies on opposite sides of the two. Neither condition
is a statement about transcendence in general: that is settled for every Sturmian word of every
slope and intercept by \cite[Theorem 5.4]{Allikvere26}, by a different route (\S\ref{ss:intercepts},
Question~\ref{q:subspace}).

Arbitrary intercepts remain open for the method of this paper (\S\ref{ss:intercepts}), though the
transcendence question there is settled in \cite{Allikvere26}. For the integer target
(\S\ref{ss:integer}) the bounded-type results here do give an ineffective bound, by restriction
from the rationals; what this paper does not do is establish or improve the \emph{effective}
integer-target bounds of \cite{Houze26} or those reported by \cite{Weaver26}. Nothing here says
anything about divergent $3x+1$ orbits.

\section{Scope and open problems}\label{sec:scope}

Four limitations of the argument, with the open problems they carry: general intercepts
(\S\ref{ss:intercepts}, Question~\ref{q:intercepts}); extending the range towards all slopes
(\S\ref{ss:aboveg}, Question~\ref{q:subspace}); the integer target (\S\ref{ss:integer}); and the
real place (\S\ref{ss:realplace}).

\subsection{General intercepts}\label{ss:intercepts}
Theorem~\ref{thm:main} covers $c_\gamma$, $1c_\gamma$, $0c_\gamma$ and the whole shift orbit of
$c_\gamma$ --- equivalently its tail-equivalence class, the countably many intercepts
$\{k\gamma\}$. It does \emph{not} cover arbitrary intercepts, and this is an obstruction rather than
an omission. Every Sturmian word begins in infinitely many squares \cite[Theorem 1]{ADQZ2001}, so
$\ice\ge2$ always; but by \cite[Theorem 1.1]{BHZ06} there are slopes $\alpha$ carrying a Sturmian
word $\omega\in X_\alpha$ with $\ice(\omega)=2$ \emph{exactly} --- namely those for which, for each
pair $(s,t)$ with $s>1$, only finitely many $k$ have $(a_k,a_{k+1})=(s,t)$ or
$(a_k,a_{k+1},a_{k+2})=(1,1,t)$. For such a word the argument yields $\om\ge2/\Av-1=1$ at $\Av=1$:
the threshold of Theorem R with $\delta=0$, which proves nothing. The full generality of
\cite[Corollary 10.5]{DJirr} therefore does not transfer to transcendence, and no claim is made for
it. For the golden slope no such word exists, since $(a_k,a_{k+1},a_{k+2})=(1,1,1)$ recurs; for
$\gamma=\beta$ whether such a word exists is open, being a statement about recurrence of patterns in
the partial quotients of $\log_2 3$.

\begin{question}[settled]\label{q:intercepts}
Is $\PH(s)$ transcendental for every Sturmian word $s$ of every intercept, at least for
$\gamma<\gs$?
\end{question}

\noindent
\textbf{Settled, and not by the method of this paper.} Allikvere
\cite[Theorem 5.4]{Allikvere26} gives transcendence for every Sturmian word of every slope and
every intercept, via the Subspace-shadow criterion \cite[Theorem 5.3]{Allikvere26}. The
limitation recorded above is therefore a limitation of the single-place Ridout route only. What
remains genuinely open here is the finer question in the preceding paragraph: whether, at
$\gamma=\beta$, a Sturmian word with $\ice=2$ exactly exists.

\subsection{Slopes above \texorpdfstring{$\gs$}{gamma*}}\label{ss:aboveg}
For $\gamma\ge\gs$ the condition \eqref{eq:T} becomes a genuine hypothesis on the partial quotients,
and Theorem~\ref{thm:main} is conditional. The boundary is sharp in our method: on noble slopes,
where $\ice=1+\varphi$ exactly, the quantity the convergent shadows deliver in the limit is
$(1+\varphi)/\Av-1$ --- a genuine limit, by Corollary~\ref{cor:height}, and not merely a lower
bound --- and it is $>1$ for $\gamma=0.82200179\ldots$ and $<1$ for $\gamma=0.84889772\ldots$; both
sides were verified (Appendix~\ref{app:verif}). So \emph{this} family of approximants cannot reach
the Ridout threshold beyond $\gs$ on noble slopes. That is a limitation of the convergent-shadow
criterion, not of transcendence and not of every single-place argument: by
Corollary~\ref{cor:nonnoble} the same criterion does reach every non-noble slope, whatever its
size. Pushing it further on noble slopes would require a better height exponent than $\Av$ or an
input stronger than Theorem R at the place $2$.

\begin{question}[settled]\label{q:subspace}
Can the range be extended towards all slopes by an $S$-unit or Subspace argument over
$\{\infty,2,3\}$, in place of the single place $2$?
\end{question}

\noindent
\textbf{Settled in the affirmative.} This is exactly what Allikvere
\cite[Theorems 5.3 and 5.4]{Allikvere26} carries out, with the slope-range bookkeeping supplied;
the threshold there is $\tau>m(\delta)$, with $m(\delta)=\max(1,\delta\log_2 3)=\Av$. The same
criterion has since been applied by Bondurant-David \cite{BondurantDavid26} to codings of
irrational rotations by arcs of any length, where irrationality is obtained unconditionally and
the corresponding transcendence statement is drawn conditionally on
\cite[Theorem 5.3]{Allikvere26}. The discussion below is retained as a description of
what the single-place route cannot reach, not as an open problem.

\noindent
This is the route sketched by Cassidy \cite[\S4.6]{Cassidy26}: build integer points
from the shadow data and apply Schlickewei's $p$-adic Subspace Theorem --- Theorem S of
Appendix~\ref{app:schlickewei} --- at the three places $\{\infty,2,3\}$, rather than Theorem R at
the one place $2$. The slope-range bookkeeping is not carried out there, as that note itself
indicates, and it is what such a proof would have to supply. The cost of the extra coordinate is
explicit: with three forms the place-product must be pushed below $H(\mathbf{x})^{-3-\varepsilon}$,
where the single-prime route needs only $H(\mathbf{x})^{-2-\varepsilon}$ with two. Against that cost one may set a concrete gain. Working at the places $2$ and $3$ together puts
both primes in $S$, so the shadow denominators $2^{\ell}-3^{k}$ may be handled with both primes
available at once, rather than at the single place $2$. That is the obstruction identified in
\S\ref{ss:notcor} --- these denominators are not $S$-units for any fixed finite $S$, so the single
prime $2$ buys no unit of exponent --- and it is the one an argument over $\{\infty,2,3\}$ would
be in a position to attack.

\subsection{The integer target}\label{ss:integer}
Two questions are attached to the realizer problem, and they differ in exactly one respect.
Problem~(2) of \cite[\S12]{DJirr} asks for the \emph{existence} of $\mu<\infty$ and $C>0$ with
$|\cdot|_2\ge C\,y^{-\mu}$ against positive \emph{integers} $y$; \cite[Open Problem 2]{DJedge} asks
for an \emph{effective} such bound. For a fixed $\mu>1$, \cite[Proposition 7.2]{DJedge} shows the
bound equivalent to a \emph{linear zero-run bound with coefficient strictly less than one} on the
Hensel digits, namely
\[
  \ell(k)\ \le\ \Bigl(1-\frac1\mu\Bigr)k+O(1) ;
\]
that is a linear bound with slope $1-1/\mu<1$, and it does \emph{not} assert $\ell(k)=o(k)$.
Theorem~\ref{thm:liouville} does not obstruct it: the shadows all have large odd denominators ---
$2^{\ell}-3^{k}=\pm1$ only for $(\ell,k)\in\{(1,1),(2,1),(3,2)\}$, by an elementary argument ---
so none is an integer, and \emph{this construction} does not establish an integer Liouville
property. The denominators of one approximating family do not control all integer approximants, so
nothing is concluded either way --- and in particular an infinite rational approximation exponent
does not exclude a finite positive-integer bound.

What the bounded-type results give, and what they do not. A finite measure against all rationals
restricts automatically to integers, an integer $y$ being a rational of height $y$: so
Corollary~\ref{thm:Bstar} and Theorem~\ref{thm:dichotomy} do yield
$|\PH(c_\gamma)-y|_2\ge C\,y^{-\mu}$ for every bounded-type $\gamma$ and every $\mu$ above the
threshold there. That \emph{partially answers the existential} problem~(2) of \cite[\S12]{DJirr},
for the slopes covered. The constants are in general ineffective, the exponent is far from $2$, and
the statement is silent at $\gamma=\beta$: there the bounded-type argument cannot be applied
unconditionally, since boundedness of the partial quotients of $\log_2 3$ is unknown. That is a
limitation of this argument, and leaves room for integer-target bounds obtained by other methods. The \emph{effective} question, \cite[Open Problem 2]{DJedge}, is untouched by
anything in this paper.

So the status is not simply ``open''. At the critical slope and intercept $0$ an effective bound
with exponent $2$ is reported by \cite{Houze26}; at every intercept there are the bounds reported
by \cite{Weaver26}, with stronger ineffective exponents. We have not inspected either proof, and we
record them as source-reported and outside the dependencies of anything proved here; we also make
no optimality claim for the exponent $2$, a rational-approximation threshold being no evidence of
optimality for positive-integer approximation. What remains open, and what this paper does not
address, is an effective integer bound at a general slope. The equivalence with a linear zero-run
bound of coefficient strictly less than one, \cite[Proposition 7.2]{DJedge}, remains the sharpest
reformulation we know.

\subsection{The real place, and a remark of L\'opez and Stoll}\label{ss:realplace}
\begin{remark}\label{rem:real}
Equation \eqref{eq:terms} shows that at the resonance slope the terms of the defining series lie in
$(\frac16,\frac13]$ and do not tend to $0$: the real series \emph{diverges}, and the $2$-adic place
is the only one available. L\'opez and Stoll reach the same point from the other side: their real
staircase diverges at $x=\beta$. Their function $F(x):=\PH_{\R}(m_x)$ on $(\beta,1]$
\cite[Definition 26]{LS09} is a devil's staircase, and in \cite[\S4]{LS09} they remark: ``The
function is similar to other devil's staircases. \dots It seems that $F$ additionally maps
irrationals to transcendental numbers. We have no proof.'' That remark concerns the \emph{real}
function $F$, for slopes $>\beta$, and is explicitly unproven. The present paper proves
transcendence for the \emph{$2$-adic} $\PH$, on $(0,\gs)$, by a different mechanism. The two
statements are about different numbers and neither implies the other.
\end{remark}

\section{Related work}\label{sec:related}

L\'opez and Stoll are the origin of the explicit study of $\PH$ on Sturmian words. Their
\cite[Theorem 1]{LS09} is the closed $2$-adic series \eqref{eq:LS09series} and
\cite[Corollary 2]{LS09} the associated generalised continued fraction; \cite[Lemma 11]{LS09} is the
one-position formula for mechanical words, with \cite[Ch.~2]{Lothaire02} for the framework;
\cite[Lemma 12]{LS09} is the rational-slope shadow; \cite[\S4]{LS09} contains the irrationality of
the real value and the remark quoted in Remark~\ref{rem:real}; and \cite[Lemma 43, \S11]{LS21} is
the term-size estimate \eqref{eq:terms} with the distribution of the terms, while
\cite[Lemma 37]{LS21} is the real form of \eqref{eq:affine}. The approximation depths used
throughout this paper are the term exponents of their 2009 series. We do not rely on
\cite[Theorem 1]{LS21}.

Three contemporaneous independent contributions should be recorded, all concerning
\emph{irrationality}. We reuse the characterisations of \cite[\S1]{DJirr}. Pham
\cite[Theorem 3, Corollaries 4--5]{Pham26}, in an unrefereed note dated 22 July 2026, transported
Dubickas's counting argument to rational $2$-adic integers and drew the conclusion that every
Sturmian parity word has irrational $\PH$-value; his Theorem 3 is moreover sensitive to the drift
of the word. Allikvere \cite[Corollary 3.4]{Allikvere26}, on 25 July 2026 --- before both of the
notes that follow --- obtained irrationality for every Sturmian word from his periodic-shadow
height bound, with the critical slope treated in his Remark~3.5. Cassidy
\cite[Theorems R and S]{Cassidy26}, in an unrefereed note of September
2026, proved by a $2$-adic repetition (Liouville) criterion that no rational with odd denominator
has an eventually Sturmian parity vector, for every slope and intercept, and for a wider class of
maps: $3x+r$, $5x+1$ at slopes below $0.804$, and Mahler's map; his second route, through initial
squares, is the method of \cite[\S10]{DJirr}. All three were found independently of \cite{DJirr} and
precede it. On the \emph{irrationality} record Pham's note of 22 July is the earliest of the
four; on the \emph{transcendence} record Allikvere's of 25 July is the earliest, and is the first
anywhere. None of the three has been refereed, and we make no
comparative claim about any of them.

Transcendence of $\PH(s)$ for Sturmian words was first proved by Allikvere
\cite{Allikvere26} in July 2026, by both the Ridout route (Theorem~4.4, slopes
$\delta<0.791798\ldots$) and a Subspace-shadow criterion proved there in full (Theorem~5.3),
the latter giving every Sturmian word of every slope (Theorem~5.4). Cassidy
\cite[\S4.6]{Cassidy26} recorded an independent and unaudited sketch of the Subspace route in
September 2026. The proof given here is independent of both, covers $c_\gamma$, $1c_\gamma$,
$0c_\gamma$ and their shifts at every irrational slope $\gamma<\gs$, and goes by Ridout's theorem
in the single-prime form \cite[Theorem 1.3]{BK18} with the Berth\'e--Holton--Zamboni bound on
initial powers. See \S\ref{ss:priority} for the dated record and \S\ref{ss:aboveg} for what the
single place $2$ cannot reach.

On the archimedean side the analogous programme is well developed: Ferenczi--Mauduit \cite{FM97},
Adamczewski--Bugeaud \cite{AB07}, and for Hecke--Mahler values Bugeaud--Laurent
\cite{BugeaudLaurent23}. As explained in \S\ref{ss:notcor}, the hypotheses of these
results are on a digit expansion, and those hypotheses have not been established for this object.

\section*{Version history}
\textbf{Version 1} (October 2026): the Ridout route, Theorems~\ref{thm:quant}--\ref{thm:main} and
Corollary~\ref{cor:uncond}, with the Lean~4 development. \textbf{Version 2}
(arXiv:2611.00108v2): the parity obstruction of \S\ref{sec:parity}, the truncation comparison of
\S\ref{sec:truncations}, the Liouville alternative and the bounded-type measure, and the related-work
record. \textbf{Version 3} (the present version) is a revision and an extension. Every
\emph{principal theorem} of Versions 1--2 is retained with its statement unchanged ---
Theorems~\ref{thm:quant}, \ref{thm:main}, \ref{thm:liouville} and \ref{thm:Bstar} and
Corollary~\ref{cor:uncond} --- but one subsidiary conclusion is \textbf{withdrawn}, and the
claim of Versions 1--2 that nothing was withdrawn is itself corrected here.

\emph{New.} \S\ref{sec:exponent} in its entirety: Proposition~\ref{prop:LSdet} (L\'opez--Stoll's
determinant, with its omitted induction supplied and the coprimality $\gcd(P_k,Q_k)=1$ added),
Proposition~\ref{prop:Sk}, Proposition~\ref{prop:signdet}, Corollary~\ref{cor:height},
Proposition~\ref{prop:depth2}, Theorem~\ref{thm:coprime} with
Lemmas~\ref{lem:swap}--\ref{lem:comm}, Theorem~\ref{thm:dichotomy} and
Corollary~\ref{cor:exact}; and Lemma~\ref{lem:nonnoble} with Corollaries~\ref{cor:nonnoble} and
\ref{cor:lambda7}, which show that \eqref{eq:T} holds at every non-noble slope --- so the only
slopes outside the reach of the single-place argument are the countably many noble ones with
$\gamma\ge\gs$ --- and that $\Lambda\ge7$ suffices for exactness.

\emph{Withdrawn.} The linear-combination conclusion of Remark~\ref{rem:sunit}: it asserted that
no integer combination of two consecutive Hensel truncations crosses the Ridout threshold. That is
false, and Remark~\ref{rem:sunit} now gives both an explicit crossing and the structural reason
(such combinations represent every sufficiently close odd-denominator rational). The determinant
identity and the subcriticality of the truncations themselves are unaffected.

\emph{Corrected.} The sign of the reduced numerator in Proposition~\ref{prop:depth2}: the
unsigned form is wrong whenever $2^{q_k}<3^{p_k}$, i.e.\ whenever $p_k/q_k>\beta$. So for
$\gamma>\beta$ the denominator is eventually negative, for $\gamma<\beta$ eventually positive, and
at $\gamma=\beta$ it alternates with the parity of the convergent, so that there the unsigned form
fails at every other level (Remark~\ref{rem:sign}). The proof of
Proposition~\ref{prop:Sk}, which requires the two-case calculation, since $v_k$ is the length-$q_k$
prefix of $1c_\gamma$ only at upper convergents. The description of the region
\eqref{eq:region}, which is \emph{not} a condition on the tail of the continued fraction:
$[0;1,10,\overline2]$ is a non-noble slope at which it fails and the golden slope a noble one at
which it holds. The distinctness argument inside Theorem~\ref{thm:dichotomy}, which now runs
through the strictly increasing depths rather than through the reduced denominators, those not
being monotone at $\gamma=\beta$. Lemma~\ref{lem:margin}, which now bounds the certified exponent
\eqref{eq:wtilde} from below instead of asserting a limit for $w_j$. The separation of the
single-level shadow exponent \eqref{eq:wsh} from $\om$ throughout the numerical tables, including
the boundary table of \S\ref{ss:aboveg} and the figures at $\gamma=\beta$. The value of $\om$ at a
rational target in \S\ref{ss:norm} --- it is $0$ under the convention \eqref{eq:omdef} used here,
not $\infty$ --- with the matching repair in Step~5 of \S\ref{sec:main} and the qualifier
``irrational'' restored in the pigeonhole bound. The threshold on $e$ in Step~1 of
\S\ref{sec:main}, which is $e>2$ for Theorem~\ref{thm:quant} and $e>\max(2\Av,2)$ only for
Theorem~\ref{thm:main}, so that Theorem~\ref{thm:quant} is unconditional as stated. The
description of the Sturmian family in \S\ref{ss:nonclaims}, whose slopes are uncountable. The word
``effective'' in Theorem~\ref{thm:Bstar}. A claim of a limit where only a bound was available, in
\S\ref{ss:aboveg}.

\emph{Supplied.} The citation for the $S$-unit claim of \S\ref{ss:notcor}. The attribution of the
concatenation identity \eqref{eq:concat} to \cite{HH97} via \cite[(8)]{LS09}. The corrected DOI for
\cite{BK18}. A theorem-by-theorem statement of what the Lean development covers
(\S\ref{ss:leancover}), replacing a summary that overstated it. And
Proposition~\ref{prop:signdet}, which obtains the coprimality the exponent argument needs from the
inherited determinant alone, so that Theorem~\ref{thm:coprime} stands as a more general statement
rather than as a necessary input.

\emph{Extended.} The Hensel-complexity census of \S\ref{ss:notcor}, from $n\le6$ to $n\le11$, with
its conclusion confined to what a finite census can establish. And the scope of the bounded-type
measure, whose restriction to $\gamma\le\beta$ is lifted, that restriction having been an artefact
of the missing height lower bound.

\emph{Restructured.} The restricted bounded-type development, formerly a section of its own, is
folded into \S\ref{sec:exponent}: its two measure lemmas become \S\ref{sec:measure} and its theorem
becomes Corollary~\ref{thm:Bstar}, the case $\Av=1$ of the general dichotomy, retained because it
needs only the elementary Lemma~\ref{lem:P}. The truncation comparison and the Hensel-digit census
move to the computational Appendix~\ref{app:comp}, and the formal-verification inventory to
Appendix~\ref{app:lean}, each with a pointer from the main text. The abstract is rewritten around
the exponent classification. A further round of corrections accompanies the move: the sign of
$\Delta_k$ is governed by $p_k/q_k$ against $\beta$ and not against $\gamma$, so it is eventually
constant off resonance and alternates only at $\gamma=\beta$ (Remark~\ref{rem:sign}); the error in
\eqref{eq:wtilde} is now computed from its own denominator, with no appeal to a height asymptotic;
Remark~\ref{rem:threshold}'s denominator comparison is restricted to $\gamma\ne\beta$, the
resonance case being carried by the numerator estimate; $\wsh$ is defined only where it is finite;
the noble boundary table is recomputed from the exact quadratic slopes, Version~2 having printed a
conservative upper bound for $\Av$ without labelling it as one; the limitations recorded in
\S\ref{ss:aboveg} are those of the convergent-shadow criterion and not of every single-place
argument; and the integer-target scope is stated consistently in
\S\ref{ss:main}, \S\ref{ss:nonclaims} and \S\ref{ss:integer} --- a finite rational measure does
restrict to integers, which partially answers problem~(2) of \cite[\S12]{DJirr} for bounded-type
slopes, without supplying effective constants.

\section*{Acknowledgments}
The author thanks Josefina L\'opez for identifying the earlier sources of several ingredients used
here --- the isometry, the one-position formula, the term-size bound of \cite[Lemma 43]{LS21}, and
the periodic approximants of \cite[Theorem 1]{LS09} --- and for the correction recorded in
Remark~\ref{rem:xi}.

Theorems~\ref{thm:quant}--\ref{thm:main} and their supporting computations were re-checked in a
separate AI session (Anthropic's Claude), working blind from the primary sources before reading the
proofs, with its own exact-arithmetic scripts. It re-established the three primary inputs from those
sources rather than from this paper: Ridout's exponent $2+\varepsilon$ with the height
$\max(|\mathrm{num}|,\mathrm{den})$, giving the threshold $\om>1$ and applying to the
odd-denominator shadows; Berth\'e--Holton--Zamboni's formula
$\ice(c_\alpha)=1+\limsup_k q_{k+1}/q_k$ with the elementary floor
$\limsup_k q_{k+1}/q_k\ge\varphi$; and the Bernstein--Lagarias convention
$\PH\circ S\circ\PH^{-1}=T$, from which \eqref{eq:affine} follows. The conjugacy map, the
periodic-value formula and the isometry were re-derived from the parity-vector definition and
checked against the closed forms used here. The height bound, the balanced-numerator bound and the
depth identity were each verified directly at every level the proof uses --- $46$ of $46$ across
four slopes --- rather than by analogy; the slope threshold $\gs$ was checked from both sides on
noble slopes; and controls on a rational target and on the quadratic irrational $\sqrt{17}\in\Zt$
both stayed within $\om\le1+O(1/\log H)$. That session also supplied the witness of
Example~\ref{ex:witness} and the quartic of the footnote in \S\ref{ss:norm}.
\S\ref{sec:measure} was outside its remit.

For Version~3 a further adversarial session (Anthropic's Claude) reproduced the computational
error described in \S\ref{ss:region} and the version history independently, in exact integer
arithmetic and from the primary sources: it recomputed the convergents of $[0;\overline{1,4,2}]$
from certified floors, confirming the level $61/75$ and the gcd $10177$ under the defective
indexing against $1$ under the correct one; it re-ran the whole of \cite[\S7.5]{DJexp} in both
indexings; it verified Lemmas \ref{lem:swap}--\ref{lem:comm} and Theorem~\ref{thm:coprime} over
$2.49$ million exact checks; it verified \cite[Lemma 19]{LS09} and
Propositions~\ref{prop:LSdet}--\ref{prop:depth2} at $83$ levels across nine slopes; it recomputed
the exponents of Corollary~\ref{cor:exact} to the digits printed; and it audited the nine points
listed in \S\ref{ss:region} and the version history against the posted Version~2. The
counter-examples and corrections recorded in the version history were found in that session.

AI assistance --- OpenAI's ChatGPT, including Astra, and Anthropic's Claude --- was used for
algebra checking, numerical verification, adversarial review, Lean formalization, literature
organization, and manuscript drafting. All conceptual development, research direction,
interpretation, and final responsibility for the mathematical content, the software and the
manuscript belong to the author.

\appendix

\section{Theorem R from Schlickewei's subspace theorem (not new)}\label{app:schlickewei}

Included for completeness only. Theorem R is \cite[Theorem 1.3]{BK18}; the argument below
re-derives it and claims no novelty. It has the mild advantage of being checkable without recourse
to \cite{Ridout58}.

\begin{theoremS}[{$p$-adic subspace theorem; \cite{Schlickewei76,Schlickewei77}, in the formulation
of \cite[Theorem 7.2.2]{BG06}}]
Let $n\ge1$, $K$ a number field, $S$ a finite subset of $M_K$. For each $w\in S$ let
$L_{1,w},\dots,L_{n,w}$ be $n$ linearly independent linear forms in $X_1,\dots,X_n$ with algebraic
coefficients. Then for every $\varepsilon>0$ the set of nonzero $\mathbf{x}\in K^{n}$ with
\[
  \prod_{w\in S}\prod_{i=1}^{n}\frac{|L_{i,w}(\mathbf{x})|_w}{|\mathbf{x}|_w}
  \le H(\mathbf{x})^{-n-\varepsilon}
\]
lies in finitely many proper subspaces of $K^{n}$.
\end{theoremS}

\begin{proposition}\label{prop:Rderiv}
Let $\xi\in\Qt$ be algebraic over $\Q$ and irrational. For every $\varepsilon>0$ there are only
finitely many $r=p/q\in\Q$ in lowest terms with $q>0$ odd and $|\xi-r|_2\le H(r)^{-2-\varepsilon}$.
Equivalently $\om(\xi)\le1$.
\end{proposition}

\begin{proof}
Take $K=\Q$, $n=2$, $S=\{\infty,2\}$, and fix an extension of $|\cdot|_2$ to $\overline{\Q}$
compatible with the given embedding $\Q(\xi)\hookrightarrow\Qt$. Set
\[
  L_{1,2}=X_1-\xi X_2,\quad L_{2,2}=X_2,\qquad L_{1,\infty}=X_1,\quad L_{2,\infty}=X_2 .
\]
At each place the two forms are linearly independent (coefficient determinant $1$) and their
coefficients are algebraic, as Theorem S requires. Let $\mathbf{x}=(p,q)$ with $p,q$ coprime
integers and $q>0$ odd. Then $|\mathbf{x}|_\infty=\max(|p|,q)=H$, while
$|\mathbf{x}|_w=\max(|p|_w,|q|_w)=1$ at every finite place $w$ by coprimality; hence
$H(\mathbf{x})=\prod_w|\mathbf{x}|_w=H$. The double product is
\[
  \text{at }\infty:\ \frac{|p|}{H}\cdot\frac{q}{H}=\frac{|p|q}{H^{2}}\le1,
  \qquad
  \text{at }2:\ |p-\xi q|_2\cdot|q|_2=|p-\xi q|_2=|\xi-p/q|_2
\]
(the last since $q$ is odd, so $|q|_2=1$), so
$\prod_w\prod_i|L_{i,w}(\mathbf{x})|_w/|\mathbf{x}|_w\le|\xi-p/q|_2$. Hence every $r=p/q$ with
$|\xi-r|_2\le H^{-2-\varepsilon}$ satisfies the hypothesis of Theorem S with $n=2$, and all such
$(p,q)$ lie in finitely many proper subspaces of $\Q^{2}$, i.e.\ finitely many lines through the
origin. A line through the origin contains at most one coprime pair $(p,q)$ with $q>0$, hence at
most one rational $p/q$. Finitely many lines, finitely many $r$. Irrationality of $\xi$ gives
$p-\xi q\ne0$, so no form vanishes on the relevant $\mathbf{x}$.
\end{proof}

\section{Computational appendix}\label{app:comp}
Everything in this appendix is \textbf{T2}: established by exact integer or $2$-adic computation,
with the precision stated. No floating-point number decides any inequality anywhere in this paper.

\subsection{Why the truncations fail, and the periodic approximants succeed}\label{sec:truncations}

The question of approximating $\PH(1c_\beta)$ at the resonance slope was first posed in
\cite{DJedge}, where the natural approximants are the Hensel truncations of the defining series
rather than the periodic shadows used here. It is worth recording exactly why that family cannot
prove a statement of this kind, since the contrast isolates what the shadows supply.

Fix $\alpha=\log_2 3$, $\beta=\log_3 2$ and $S_i=\lfloor i\alpha\rfloor$, and write
$\PH(1c_\beta)=-\frac13\sum_{i\ge0}3^{-i}2^{S_i}$ in the convention of
\cite[Theorem 4.1]{DJedge} (Remark~\ref{rem:xi}). Its $N$-term truncation is
\[
  \Xi_N=-\frac{C_N}{3^{N}},\qquad C_N:=\sum_{i<N}3^{\,N-1-i}2^{S_i}\in\Z_{>0},
\]
so $P_N:=-C_N$ and $Q_N:=3^{N}$. The fraction is already reduced: the $i=N-1$ term is $2^{S_{N-1}}$
and every other term is divisible by $3$, so $3\nmid C_N$.

\begin{proposition}[Determinant identity]\label{prop:det}
For every $N\ge1$,\; $P_NQ_{N+1}-P_{N+1}Q_N=+3^{N}2^{S_N}$.
\end{proposition}

\begin{proof}
From the definition, $C_{N+1}=3C_N+2^{S_N}$. Hence
$P_NQ_{N+1}-P_{N+1}Q_N=(-C_N)3^{N+1}+C_{N+1}3^{N}=3^{N}(C_{N+1}-3C_N)=3^{N}2^{S_N}$.
\end{proof}

\begin{remark}[The determinant is an $S$-unit, and the product formula prices it]\label{rem:sunit}
Write $D_N=3^{N}2^{S_N}$. Then $|D_N|_2|D_N|_3|D_N|_\infty=2^{-S_N}\cdot3^{-N}\cdot3^{N}2^{S_N}=1$
exactly: $D_N$ is an $S$-unit for $S=\{2,3,\infty\}$, so its $2$-adic depth is paid, to the last
bit, by its archimedean size. Consequently
$\vtwo(D_N)/\log_2|D_N|=S_N/(N\log_2 3+S_N)\to\frac12$, the exponent a Minkowski-generic lattice
vector already achieves. That is the whole of what the product formula gives, and it concerns the
truncations \emph{individually}.

Versions 1--2 drew a further conclusion --- that no linear combination of two consecutive
truncations can cross the threshold, the obstruction being a conservation law rather than a loose
estimate. \textbf{That conclusion is false, and it is withdrawn.} The reason is structural. From
$C_{N+1}=3C_N+2^{S_N}$ the two vectors satisfy $V_{N+1}=3V_N+(-2^{S_N},0)$, where
$V_N:=(P_N,Q_N)$. Hence for \emph{any} rational $r=p/q$ with odd $q$ and
$\vtwo(\Xi-r)\ge S_N$, the integer
\[
  v=-\frac{3^{N}p+qC_N}{2^{S_N}}
\]
is well defined, and with $u=q-3v$ one has $uV_N+vV_{N+1}=(3^{N}p,\,3^{N}q)$, which reduces to
$r$ itself. Unrestricted integer combinations of two consecutive truncations therefore represent
every sufficiently close odd-denominator rational --- including the periodic shadows of
\S\ref{sec:main}, which do cross the threshold. An explicit crossing, found at $N=8$: with
$V_8=(-13349,6561)$ and $V_9=(-44143,19683)$,
\[
  4404\,V_8-1455\,V_9=(5439069,\,255879)=6561\cdot(829,\,39),
\]
and for $r=829/39$ one has $\vtwo(\Xi-r)=26$ and $H(r)=829$, so
$\wsh(r)=26/\log_2 829-1=1.6817\ldots$ and the approximation exponent is
$26/\log_2 829=2.68173\ldots>2$; the crossing is exact, since $2^{26}=67108864>829^{2}=687241$.

What survives is the determinant identity (Proposition~\ref{prop:det}), the subcriticality of the
truncations themselves (Proposition~\ref{prop:trunc}), and the following finite measurement
(\textbf{T2}): over all lattice vectors $uV_N+vV_{N+1}$ with $|u|,|v|\le24$, $8\le N\le44$, odd
denominator, and within certified $2$-adic precision, the largest approximation exponent attained
is $1.684597$, against $0.950642$ for a single truncation. The counterexample above has
$(u,v)=(4404,-1455)$ and so lies far outside that box, which is why the search did not see it.
The honest conclusion is the one Proposition~\ref{prop:trunc} already gives: a truncation
\emph{by itself} is subcritical, and that is why the shadows and not the truncations are used.
\end{remark}

\begin{proposition}[Truncations are subcritical against the Weil height]\label{prop:trunc}
$S_N-\log_2 Q_N\in(-1,0]$ for every $N$, while $S_N-\log_2 H(\Xi_N)=-\log_2 N+O(1)$.
\end{proposition}

\begin{proof}
Since $2^{\alpha}=3$ we have $2^{S_i}=2^{i\alpha-\{i\alpha\}}=3^{i}2^{-\{i\alpha\}}$, so each term of
$C_N$ equals $3^{N-1}2^{-\{i\alpha\}}\in(\tfrac12 3^{N-1},3^{N-1}]$ --- this is \eqref{eq:terms}
again. Summing the $N$ terms, $\tfrac12N3^{N-1}<C_N\le N3^{N-1}$, so
$H(\Xi_N)=\max(C_N,3^{N})=C_N$ once $N\ge4$ and
$\log_2 H(\Xi_N)=N\log_2 3+\log_2 N-\log_2 3+O(1)$. Meanwhile $S_N=N\alpha-\{N\alpha\}$ gives
$S_N-\log_2 Q_N=-\{N\alpha\}\in(-1,0]$, and subtracting the two displays gives the second claim.
\end{proof}

Both propositions are \textbf{T1}; both were checked in exact integer arithmetic
(Appendix~\ref{app:verif}). The contrast with \S\ref{sec:main} is now explicit. A truncation has
depth $S_N\approx N\log_2 3$ against height $\approx N\log_2 3+\log_2 N$, so its exponent tends to
$1$ --- it is \emph{sub}critical, and it is subcritical because the Weil height, not the
denominator, is what Theorem R and the $p$-adic Liouville inequality use. A shadow $\PH(W^{\infty})$
has depth at least $e\,|W|$ against height at most $\Av|W|+O(\log|W|)$, so its exponent has limit
inferior at least $e/\Av>2$. The gain is in the depth and not in the height: a Sturmian prefix repeats, with initial
power at least $1+\varphi$ by Proposition~\ref{prop:icefloor}, whereas a truncation of a series
repeats not at all. That is the whole of the difference.

\subsection{The Hensel-digit census at the resonance slope}\label{ss:hensel}
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
factor length $n$ & $6$ & $9$ & $11$ & $12$ & $13$ & $14$ \\
\midrule
Hensel digits of $\PH(c_{\log_3 2})$ & $64$ & $512$ & $2048$ & $4092$ & $7876$ & $13059$ \\
the maximum $2^{n}$                  & $64$ & $512$ & $2048$ & $4096$ & $8192$ & $16384$ \\
expected shortfall $2^{n}e^{-W/2^{n}}$ & $0.0$ & $0.0$ & $0.0$ & $7.6$ & $352.7$ & $3399.7$ \\
the parity word $c_{\log_3 2}$       & $7$ & $10$ & $12$ & $13$ & $14$ & $15$ \\
\bottomrule
\end{tabular}
\end{center}

\noindent
The census is computed from $25\,779$ certified digits, obtained from the level
$k=9$ approximant $S_9$ of \S\ref{sec:exponent}, whose agreement with $\PH(c_\beta)$ to
valuation $q_9+q_{10}-2=25\,779$ is Proposition~\ref{prop:depth2}. The digits attain the
\emph{maximum} $2^{n}$ at every length $n\le11$, while the parity word is Sturmian on the nose.
What this proves, and all that it proves, is the following. The Hensel digit word of
$\PH(c_\beta)$ is \textbf{not Sturmian} --- a Sturmian word has exactly $n+1$ factors of length
$n$, and $2048\ne12$ --- and it admits no complexity bound $Cn$ with $C<2048/11=186.2\ldots$. So
the Hensel-digit hypotheses of the criteria recalled in \S\ref{ss:notcor} have not been
established for this object; the census does not \emph{disprove} an asymptotic complexity
hypothesis with a larger constant, which is why \S\ref{ss:notcor} claims only non-establishment. From
$n=12$ the census falls short of $2^{n}$, and the shortfalls $4$, $316$, $3325$ sit close to the
figures $2^{n}e^{-W/2^{n}}=7.6$, $352.7$, $3399.7$ that a sequence indistinguishable from random
would give over $W=25\,779-n+1$ windows; that is consistent with full complexity, though
overlapping windows are not independent trials and the comparison is heuristic. This is
\textbf{T2}: measured, with the precision stated. It does \emph{not} prove full complexity at
every length, nor non-automaticity, nor that an asymptotic linear bound with some larger constant
is impossible, and none of those is claimed. (It is also consistent with the closing conjecture of \cite{LS09}, that $\PH$ ``always maps
Sturmian words to infinite words of full complexity''.)

\emph{Second, the denominators are not $S$-units.} Our approximants are the periodic shadows
$\PH(W^\infty)=c_W/(2^{\ell}-3^{k})$ of Proposition~\ref{prop:shadow}. No fixed finite set $S$ of
primes contains the prime divisors of $2^{\ell}-3^{k}$ for all $\ell,k$. This is a consequence of the
finiteness theorem for $S$-unit equations: if $2,3\in S$ and $2^{\ell}-3^{k}$ were an $S$-unit $u$,
then $2^{\ell}/u-3^{k}/u=1$ would be a two-term $S$-unit equation, which has only finitely many
solutions \cite{Evertse84,EvertseGyory15}; so only finitely many pairs $(\ell,k)$ can occur. Only the
finiteness is used, so the ineffectivity of that theorem costs nothing here. In the Adamczewski--Bugeaud
construction the denominators are $b^{s}-b^{r}$, supported on the primes of $b$ together with
$b^{s-r}-1$, and Ridout's $S$-unit refinement buys a full unit of exponent when the denominator is
an $S$-unit. We get no such gain. This is exactly why the threshold in \eqref{eq:T} is $2\Av$ and
not $\Av$, and why initial squares --- $\ice\ge2$, which holds for every Sturmian word
\cite[Theorem 1]{ADQZ2001} --- are \emph{not} enough at $\Av=1$: they give $\om\ge1$, the Ridout
borderline, which proves nothing. The entire margin of the proof is the amount by which
Berth\'e--Holton--Zamboni's floor $1+\varphi=2.6180\ldots$ exceeds $2$.

\subsection{Exact-arithmetic verification}\label{app:verif}

All computations are in exact integer or rational arithmetic; no floating-point number decides any
inequality. Slopes are pinned by a certified integer interval and every floor or ceiling used to
build a word is checked to agree at both endpoints. Approximation exponents are reported as the
certified interval $[D/\mathrm{bitlen}(H)-1,\;D/(\mathrm{bitlen}(H)-1)-1]$, since
$\mathrm{bitlen}(H)-1\le\log_2 H<\mathrm{bitlen}(H)$. Scripts accompany this paper in
\texttt{verification/}.

\emph{Primitives.} $\PH$ was implemented twice: once from the closed form of
\cite[Proposition 2.1]{DJirr} and once, independently, from the parity-vector definition alone via
the recursion $\PH(v)=2\PH(\sigma v)$ or $(2\PH(\sigma v)-1)/3$ according to $v_0$. The closed
form, the periodic-value formula of Proposition~\ref{prop:shadow}, and the isometry of
Proposition~\ref{prop:iso} were then checked against the independent implementation in $300$, $200$
and $300$ exact random trials respectively; all matched.

\emph{The 2009 series.} Equation \eqref{eq:LS09series} was evaluated in exact $2$-adic arithmetic
and compared with the independently computed $\PH(1c_\alpha)$: agreement was exact modulo $2^{4000}$
at all three slopes tested (golden, $\sqrt2-1$, $\log_3 2$; $16$, $9$, $9$ terms). The $j$-th term
has $\vtwo=q_{j+1}+q_j-1$, which coincides with the depth law at the convergents from above.

\emph{Depth law and height bound across the $\gs$ range (this audit).} The depth identity
$\lcp(c_\gamma,W^{\infty})=q_{k+1}+q_k-2$ and the Step-2 bound \eqref{eq:hbound} were re-checked at
\emph{every} convergent level, both parities, on six slopes spanning the range of
Corollary~\ref{cor:uncond} and crossing $\gs$. Words were generated at $300$ decimal digits, which
for the lengths used exceeds the nearest-integer distance of $j\gamma$ by more than $200$ orders of
magnitude; all heights, $c_W$, denominators and gcds are exact integers.

\begin{center}\footnotesize
\begin{tabular}{@{}lccccc@{}}
\toprule
slope $\gamma$ & $\gamma$ & $\Av$ & $\gamma<\gs$ & depth $=q_{k+1}+q_k-2$ & \eqref{eq:hbound} holds\\
\midrule
$\log_3 2$ (resonance)      & $0.6309298$ & $1$         & yes & all $k$ & all $k$\\
$(\sqrt5-1)/2$              & $0.6180340$ & $1$         & yes & all $k$ & all $k$\\
$\sqrt2-1$                  & $0.4142136$ & $1$         & yes & all $k$ & all $k$\\
$\sqrt3-1=[0;1,2,1,2,\dots]$& $0.7320508$ & $1.1602731$ & yes & all $k$ & all $k$\\
$(\sqrt{21}-3)/2=[0;1,3,1,3,\dots]$ & $0.7912878$ & $1.2541616$ & yes & all $k$ & all $k$\\
$2\sqrt2-2=[0;1,4,1,4,\dots]$       & $0.8284271$ & $1.3130259$ & \emph{no} & all $k$ & all $k$\\
\bottomrule
\end{tabular}
\end{center}

\noindent The last slope lies above $\gs$ and is a control: \eqref{eq:T} still holds there, since
its partial quotients give $\limsup_k q_{k+1}/q_k\ge4$ and hence $\ice\ge5>2\Av=2.626$, with a
measured exponent $1+w$ reaching $4.44$ on the odd levels. This confirms that $\gs$ is sufficient
and not necessary, as \S\ref{ss:aboveg} states. On the slopes with $\Av>1$ the exponent dips below
$2$ at some individual even levels (e.g.\ $1.80$ and $1.95$ for $\sqrt3-1$); this is harmless, the
hypothesis of Theorem~\ref{thm:main} being a limit superior over prefixes and not a condition at
every level.

\emph{The truncation propositions of \S\ref{sec:truncations}.} The determinant identity
$P_NQ_{N+1}-P_{N+1}Q_N=+3^{N}2^{S_N}$ was confirmed in exact integer arithmetic for
$N=1,\dots,120$, with $\vtwo(D_N)/\log_2|D_N|$ rising to $0.49974$ at $N=120$, against the limit
$\frac12$ of Remark~\ref{rem:sunit}. For Proposition~\ref{prop:trunc}, $S_N-\log_2 Q_N$ was found in
$(-1,0]$ at every $N$ tested, while $S_N-\log_2 H(\Xi_N)+\log_2 N$ stayed in $[0.83,1.68]$ for
$N=3,5,10,40,160,640,2560$ --- bounded, as claimed. The crossover $C_N>3^{N}$ first occurs at $N=4$.

\emph{Depth identity and heights.} For the prefixes of $c_\gamma$ at the convergent lengths,
$\lcp(c_\gamma,W^{\infty})=q_{k+1}+q_k-2$ was confirmed at $46$ of $46$ levels across four slopes
(golden $19$, $\sqrt2-1$ $11$, $[0;5,1,5,1,\dots]$ $9$, $\log_3 2$ $7$); the variant with $-1$ in
place of $-2$ therefore holds at $0$ of $46$, i.e.\ fails at all $46$. The bound $c_W\le3\ell\max(2^{\ell},3^{k})$ and the bound \eqref{eq:hbound}
each held at $46$ of $46$ levels, checked for these prefixes directly rather than by analogy.

\emph{Trend of $\wsh$.} The following trends concern limits or limit superiors, as specified.
For the golden slope $1.5654,1.5853,1.5977,1.6028,1.6102,1.6122,1.6151,1.6158,1.6169$
at $k=12,\dots,20$ against the limit $\varphi=1.618034$; for $\sqrt2-1$ to $2.41407$ against
$1+\sqrt2=2.414214$; for $[0;5,1,5,1,\dots]$ the ratios $q_{k+1}/q_k$ do not converge --- they
oscillate between $t=(5+\sqrt{45})/2=5.85410\ldots$, the positive root of $t^{2}-5t-5=0$, and
$1+1/t=1.17082\ldots$, so that $\liminf=1.17082\ldots$ and $\limsup=5.85410\ldots$ --- and along
the larger-ratio subsequence
$\wsh$ rises to $5.853$ against that $\limsup$ of $5.854$; and at $\gamma=\log_3 2$ all seven
computed levels have $\wsh>1$, reaching $23.274$.

\emph{Boundary, both sides.} On noble slopes, where $\ice=1+\varphi$ exactly and the margin is
smallest. The slopes are the exact quadratic irrationals named in the first column, and $\Av$ and
$\lim\wsh$ are computed from them to the digits shown; Version~2 printed instead a deliberate
\emph{upper} bound for $\Av$ with the matching \emph{lower} bound for the limit (e.g.\ $1.302873$
and $1.009432$ in the second row), which was conservative but was not labelled as such. Whether a
row lies inside or outside $\gs$ is decided by the exact comparison $1+\varphi$ against $2\Av$,
not by the displayed decimals. The last column records only whether the \emph{convergent-shadow
family} reaches the Ridout threshold; a row lying outside says that this family does not prove
transcendence at that slope, not that $\om\le1$ there --- and by
Corollary~\ref{cor:nonnoble} these noble slopes are the only ones where the question arises:
\begin{center}
\begin{tabular}{lccccl}
\toprule
slope & $\gamma$ & $\Av$ & $\lim\wsh=\frac{1+\varphi}{\Av}-1$ & measured $\max\wsh$ & side of $\gs$ \\
\midrule
$[0;\overline1]$     & $0.61803399$ & $1.00000000$ & $1.61803399$ & $1.616895$ & inside \\
$[0;1,4,\overline1]$ & $0.82200179$ & $1.30284201$ & $1.00947925$ & $1.009305$ & inside \\
$[0;1,5,\overline1]$ & $0.84889772$ & $1.34547106$ & $0.94581219$ & $0.945573$ & outside \\
$[0;1,8,\overline1]$ & $0.89602865$ & $1.42017181$ & $0.84346287$ & $0.843273$ & outside \\
\bottomrule
\end{tabular}
\end{center}

\emph{Controls.} On rational targets $\PH(W_0^{\infty})$, with the target itself and all height-$1$
shadows excluded, the worst exponent over all other prefix shadows was $0.25$, $0.60$, $1.00$,
$1.00$ for four test words. The relevant bound is height-dependent, not a flat ceiling at $1$:
for a fixed rational $\xi$ and any $r\ne\xi$, Lemma~\ref{lem:hlow} gives
$|\xi-r|_2\ge1/\bigl(2H(\xi)H(r)\bigr)$, i.e.\
$\wsh(r)\le\log_2\bigl(2H(\xi)\bigr)/\log_2 H(r)$, which tends to $0$ as $H(r)\to\infty$ but
exceeds $1$ for small $H(r)$. The observed values are consistent with that, and we report them as
observations. On the quadratic irrational $\sqrt{17}\in\Zt$
(computed by bitwise Hensel lifting to $2^{1400}$ and verified), an exhaustive search over all
coprime $p/q$ with $q$ odd and $H\le1200$ gives, band by band, worst exponents
$0.26$, $1.58$, $1.89$, $0.77$, $0.73$, $1.44$, $0.92$, $0.88$, $1.18$, $0.90$ for
$H\in[2^{1},2^{11})$ --- each within the Liouville cap $1+\log_2 9/\log_2 H$ and decaying toward
$1$. The contrast with the previous paragraph is the point of Lemma~\ref{lem:margin}: for an algebraic
target the excess over $1$ \emph{is} the slack and vanishes, whereas under \eqref{eq:T} the
certified lower exponents for $\PH(c_\gamma)$ retain a fixed positive excess over $1$.

\emph{The parity dichotomy and the witness.} For $1c_\gamma$ the prefix power at the length-$q_n$
prefix equals $1$ at every even $n$, confirmed at every even level of four slopes; an exhaustive
sweep over every prefix length $\ell<900$ found the maximum prefix power attained at $\ell=q_n$ with
$n$ odd and nowhere else. The witness of Example~\ref{ex:witness} was computed as reported there.

\emph{Transfer and sign.} The identities \eqref{eq:affine} were verified exactly modulo $2^{400}$ at
three slopes. The sign check of Remark~\ref{rem:xi} was performed modulo $2^{3000}$ with $1893$
terms.

\section{Formal verification: what the Lean development covers}\label{app:lean}
The formalisation \cite{DJlean} has exactly one axiom, Theorem R, and no \texttt{sorry} outside an
explicitly labelled stub file. Its coverage is uneven, and the table below is the authoritative
statement of it; it is taken from the development's own statement inventory, not inferred from the
axiom list.

\begin{center}
\begin{tabular}{@{}p{0.40\textwidth}p{0.52\textwidth}@{}}
\toprule
result & in Lean? \\
\midrule
Proposition~\ref{prop:iso} (isometry)                      & proved \\
Proposition~\ref{prop:shadow} (periodic shadows)           & proved \\
Proposition~\ref{prop:bhz32} (conjugate of a standard word) & not needed by the Lean route \\
Proposition~\ref{prop:height} (height of a shadow)         & proved, with no axiom \\
Definition~\ref{def:ice} ($\ice$)                          & formalised \\
Proposition~\ref{prop:icefla} (the $\ice$ formula)         & \textbf{not} formalised, and not used \\
Proposition~\ref{prop:icefloor} ($\ice\ge1+\varphi$)       & inequality proved; equality case not \\
Proposition~\ref{prop:irr} (irrationality)                 & not used at all \\
Theorem R (Ridout, single prime)                           & \textbf{axiom} \\
Theorem~\ref{thm:quant} (quantitative $\om$ bound)         & \textbf{not} formalised \\
Theorem~\ref{thm:main} (transcendence under \eqref{eq:T})  & conclusion proved at $\gamma<\gs$,
   shifts included; \eqref{eq:T} is not a stated Lean hypothesis \\
Corollary~\ref{cor:uncond} (unconditional range)           & \textbf{proved in full}, shifts included \\
Theorem~\ref{thm:liouville} (Liouville alternative)        & \textbf{not} formalised \\
Theorem~\ref{thm:Bstar} (bounded-type measure)             & \textbf{not} formalised \\
Theorem~\ref{thm:coprime} (Christoffel coprimality)        & arithmetic core proved; Lemmas
   \ref{lem:swap} and \ref{lem:comm} are hypotheses \\
\S\ref{sec:parity}, \S\ref{sec:truncations}, \S\ref{sec:exponent}, \S\ref{sec:scope}
                                                           & \textbf{not} formalised \\
\bottomrule
\end{tabular}
\end{center}

\noindent
So the headline Corollary~\ref{cor:uncond} is formalised in full, while the quantitative
Theorem~\ref{thm:quant}, the Liouville alternative, the bounded-type measure and the whole of
\S\ref{sec:exponent} are not. For Theorem~\ref{thm:coprime} the module added for Version~3 proves
the concatenation identity \eqref{eq:concat} on the development's own carry function, the rotation
identity \eqref{eq:rot21}, the two facts that the wall is a unit at $2$ and at $3$, and the
separation step; the Christoffel combinatorics of Lemmas~\ref{lem:swap} and \ref{lem:comm} enters
as an explicit hypothesis, exactly as it does for the $\ice$ formula elsewhere in the development.

%% ---------------------------------------------------------------------------
%% Bibliography embedded for a single-file submission.  Generated from
%% refs.bib with bibtex, style amsplain, and inserted verbatim; identical to
%% the two-file version.  No external .bib or .bbl is required, and no BibTeX
%% or Biber run is needed: pdflatex alone suffices.
%%
%% \bibliographystyle{amsplain} is retained deliberately and is NOT a BibTeX
%% dependency: amsart reads it to set the bibliography label format (AMS "N."
%% labels).  Dropping it silently reverts all 37 labels to the bracketed "[N]"
%% form.  It only writes \bibstyle to the .aux, which nothing reads unless
%% BibTeX is run, and amsplain.bst is never opened at compile time.
%% ---------------------------------------------------------------------------
\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}